\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array,tabularx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,backgrounds,shapes.geometric}
\usepackage{needspace}
\usepackage{cite}
\usepackage[backref=page]{hyperref}
\definecolor{linkblue}{RGB}{0,72,186}
\definecolor{ink}{RGB}{40,40,40}
\definecolor{tealblue}{RGB}{0,110,140}
\definecolor{rust}{RGB}{180,80,30}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Reading OpenAI's Proof of the Extended Riemann Hypothesis: An Introduction to Arithmetic Tensor Geometry},pdfauthor={Tokuhiro Eto}}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\crefformat{section}{#2\S#1#3}\crefformat{subsection}{#2\S#1#3}
\crefrangeformat{section}{#3\S\S#1#4--#5#2#6}\crefrangeformat{subsection}{#3\S\S#1#4--#5#2#6}
\crefmultiformat{section}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefmultiformat{subsection}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefformat{equation}{#2(#1)#3}
\Crefformat{section}{#2\S#1#3}\Crefformat{subsection}{#2\S#1#3}\Crefformat{equation}{#2(#1)#3}
\Crefrangeformat{section}{#3\S\S#1#4--#5#2#6}\Crefrangeformat{subsection}{#3\S\S#1#4--#5#2#6}
\Crefmultiformat{subsection}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\Crefmultiformat{section}{#2\S\S#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\renewcommand*{\backrefalt}[4]{\ifcase #1 \or\ (Cited on p.~#2.)\else\ (Cited on pp.~#2.)\fi}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\soft}{\operatorname{soft}}
\newcommand{\Blow}{\mathcal B_{\mathrm{low}}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\leanb}[1]{\texttt{\hyphenchar\font=-1\relax #1}}

\begin{document}
\sloppy
\title[Reading OpenAI's proof of the extended Riemann hypothesis]{Reading OpenAI's Proof of the Extended Riemann Hypothesis\\[4pt] {\normalfont\large An Introduction to Arithmetic Tensor Geometry}}
\author{Tokuhiro Eto}
\address{Universit\'{e} Claude Bernard Lyon 1, CNRS, Centrale Lyon,
 INSA Lyon, Universit\'{e} Jean Monnet, ICJ UMR5208,
 69622 Villeurbanne, France}
\email{eto@math.univ-lyon1.fr}

\begin{abstract}
What does the geometry of tensors have to do with the distribution of prime numbers? On 12 December 2026, OpenAI released a Lean-formalized proof of the extended Riemann hypothesis for the Dedekind zeta functions of all number fields. This article introduces the mathematical ideas behind the proof.
At its heart is a new way of measuring arithmetic information: tensors are given geometric positions, and a product formula relates local divisibility to global size. This framework, known as arithmetic tensor geometry, turns a hypothetical excess of primes into an upper bound for an information gain, while an independent geometric construction forces the same gain to be large.
We explain why this framework works, what it replaces in the earlier Alp\"oge--Claude proof, and what each approach contributes to mathematics beyond its final theorem. We also independently verify the Lean development and examine, partly through formal proofs, whether its statements capture the intended mathematical conjectures.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

On 12 December 2026 OpenAI added to its public collection of mathematical manuscripts a proof of the extended Riemann hypothesis (ERH) for Dedekind zeta functions \cite{OAI-ERH}, together with a Lean formalization \cite{OAI-LEAN}:
\begin{quote}
\emph{For every number field $K$, every zero of $\zeta_K(s)$ in $0<\Re s<1$ lies on $\Re s=\frac12$.}
\end{quote}
The case $K=\Q$ is the Riemann hypothesis. The release also derives the corresponding statements for finite-order Hecke $L$-functions, and for Artin $L$-functions (zeros and poles in the strip). For Dirichlet $L$-functions and finite-order Hecke $L$-functions over $\Q(\sqrt{-3})$, it strengthens the same group's earlier zero-free region $\Re s>7/8$ \cite{OAI-QRH}. Two published reports state that the formal development compiles and is accepted by several independent kernel checkers, and that it uses only the three standard axioms \cite{Rubinstein-ERHcheck,Sutherland-ERH}. We have repeated these checks ourselves (\cref{sec:formalization}).

Three weeks earlier Alp\"oge had released a formal proof, found with Claude, of the Riemann hypothesis and of GRH for Dirichlet $L$-functions \cite{Alpoge2026note}. Sernau and collaborators then shortened it considerably \cite{GrhLean2026}. We described both in \cite{Eto2026v1,Eto2026shortened}, and reconstructed Alp\"oge's proof in full in \cite{Eto2026monograph}. The OpenAI paper also mentions announced AI-assisted proofs of ERH for totally real and CM fields by other parties \cite[\S1.1]{OAI-ERH}.

This paper is an introduction to the OpenAI proof. It is neither a summary of the 145-page manuscript nor a reconstruction of the proof. We ask four questions. What did the new framework make possible that was difficult in the previous proof? What survives of our divisibility--amplification--cost-control reading of that proof, and what lies beyond it? Why does the framework of the proof, arithmetic tensor geometry \cite{OAI-EUC,OAI-ATG,OAI-ADL}, work? And what does each of the two proofs contribute beyond its final theorem? To answer these questions we explain the structure of the proof and the framework in which it is written.

\subsection*{The proof in brief}
The model is Stepanov's method for counting points on curves over finite fields, in Bombieri's form. There, a nonzero function that vanishes to high order at every rational point must have many poles. Over $\Z$, the analogue of the rational points is the set of primes $p$ near a large scale $X$, and vanishing at $p$ means divisibility by $p$.

If the Riemann hypothesis failed, a zero off the line would produce a persistent excess of primes in certain logarithmic windows near $X$, counted with weight $(p-1)\log p/p^2$ (the weight comes from Dwork's $p$-adic analysis; \cref{subsec:tags}). The proof works with an auxiliary object that is ``divisible'' at all these primes with multiplicity $m\approx X^{1/2-\delta}$. The multiplicity is supplied by Frobenius at a fixed auxiliary prime $q$, through $b^m\equiv b\pmod q$ for $m$ a power of $q$. The object is not a number but a tensor whose indices are placed in the plane.

Its information content is measured by functionals that behave like a soft logarithm of rank and combine direct sums by a log-sum-exp whose temperature is the mean width of the positions: one in characteristic $0$, one at each prime $p$, which detects divisibility, including that of higher elementary divisors invisible in the entries, and one modulo $q$. A product formula, reducing to the classical one on scalars, links them to archimedean size. This framework is \emph{arithmetic tensor geometry} (\cref{sec:tensors,sec:atg}). The product formula and the excess of primes force a certain information gain, the \emph{excess per output} $e(T)$, to be $o(1)$. A separate geometric construction never uses the excess of primes or the primes $p$. It produces an admissible tensor whose excess per output is at least a constant times $A=\lfloor\sqrt{\log m}\rfloor$. Since $A\to\infty$, this is a contradiction.

\subsection*{Main findings}
\emph{The architecture.} The proof is a two-sided bound for the single quantity $e(T)$. All the analytic arithmetic, and all the arithmetic at the counted primes $p$, is in the upper bound: the zero, the explicit formula, Dwork's congruences and the tensor product formula. The lower bound is a construction in convex and spectral geometry together with base-$q$ digit arithmetic at the auxiliary prime (\cref{sec:architecture,sec:numberfields}). In the Lean development it is proved for every pair of functionals satisfying a short list of axioms.

\emph{The comparison.} In our reading, Chebyshev's principle in product-formula form, the amplification ledger and the balance of a gain linear in $m$ against a cost quadratic in $m$ survive from the earlier proofs. Divisibility now comes from Dwork's congruence at every unramified prime and multiplicity from Frobenius at a second prime, and nothing is projected. Complex multiplication, theta towers and the Galois-cohomological control of denominators thus leave the central mechanism; class field theory, Chebotarev's theorem and Hecke's theory remain indispensable elsewhere. What lies beyond the earlier paradigm is the role of nondegeneracy, Bombieri's ``$f\neq0$''. The earlier proofs use it inside one inequality. Here it is a second, independent lower bound for the quantity that the inequality bounds from above, and this bound depends neither on the counted primes nor on the excess, although it uses $q$ and digit arithmetic in $\OO_K$ (\cref{sec:comparison,sec:unified}). Neither proof is simply an improvement of the other, and each contributes something beyond its final theorem: the Alp\"oge--Claude proof obtains a one-sided square-root bound for a weighted prime sum directly from its mechanism, before any zero is excluded (the bound itself also follows classically from GRH), while the OpenAI proof reaches every number field at the price of a new theory and a long geometric construction. \Cref{tab:tradeoffs} sets out these trade-offs.

\subsection*{What we did and did not do}
We read the outline of \cite{OAI-ERH} (\S\S1--2 there) in full, and the cited parts of the remaining sections and of \cite{OAI-EUC,OAI-ATG,OAI-ADL}. We compiled the Lean development on our own machine, checked its axioms, replayed it with \texttt{leanchecker} and with the independent kernel lean4lean, and ran Comparator on both challenge files. We also audited, partly in Lean, whether the five formal statements mean what they should (\cref{sec:formalization}). We did \emph{not} verify that the Lean proof follows the paper step by step; that correspondence rests on reading the source. We independently checked every numerical example and several key computations: Bombieri's bound, the weight $d_p$, the constant in the lower bound and the product formula on examples. Statements we have not checked are marked as such, and citations of \cite{OAI-ERH} use its printed theorem numbers. All mathematics described here is due to the authors of the respective works; we make no claims about priority.
\section{The statements and the scope of the proofs}\label{sec:statements}

\subsection{Dedekind zeta functions and the OpenAI theorem}
Let $K$ be a number field of degree $d=[K:\Q]$ with ring of integers $\OO_K$. For a nonzero ideal $\mathfrak a$ write $N\mathfrak a=|\OO_K/\mathfrak a|$. The Dedekind zeta function
\[
 \zeta_K(s)=\sum_{\mathfrak a\neq0}N\mathfrak a^{-s}=\prod_{\mathfrak p}\bigl(1-N\mathfrak p^{-s}\bigr)^{-1}\qquad(\Re s>1)
\]
extends meromorphically to $\C$ with a single simple pole at $s=1$ (Hecke). It satisfies a functional equation relating $s$ and $1-s$. Its zeros in the \emph{critical strip} $0<\Re s<1$ are its nontrivial zeros. The \emph{extended Riemann hypothesis} (ERH) asserts that they all lie on the \emph{critical line} $\Re s=\frac12$. For $K=\Q$ this is the Riemann hypothesis (RH).

If $F/K$ is Galois, every zero or pole in the open strip of an Artin $L$-function of $F/K$ is a zero of $\zeta_F$ \cite[Prop.~3.4]{OAI-ERH} (by Brauer induction, Heilbronn's character argument and an inequality of Foote and Murty). This yields the corollaries in \cref{thm:main}, and GRH for Dirichlet $L$-functions (\cref{sec:numberfields}).

\begin{theorem}[{\cite[Thm.~1.1, Cor.~1.2]{OAI-ERH}}]\label{thm:main}
For every number field $K$, every zero of $\zeta_K(s)$ in $0<\Re s<1$ lies on $\Re s=\frac12$. In the strip $0<\Re s<1$, all zeros of finite-order Hecke $L$-functions, and all zeros and poles of Artin $L$-functions over any number field, lie on $\Re s=\frac12$.
\end{theorem}

The statement about Artin $L$-functions concerns zeros \emph{and poles} in the open strip. It is \emph{not} Artin's holomorphy conjecture, and the paper says explicitly that its argument does not exclude poles on the critical line \cite[\S1]{OAI-ERH}. Only Hecke characters of finite order are covered; Gr\"o{\ss}encharaktere of infinite order are not.

\subsection{The formal statements}\label{subsec:formalstatements}
The Lean development states five theorems as challenges for the checking tool Comparator \cite{OAI-LEAN}: RH in Mathlib's formulation, GRH for primitive Dirichlet characters, ERH, and the Hecke and Artin statements of \cref{thm:main}. We ran Comparator on both challenge files and it accepted both. One subtlety concerns ERH. Mathlib's Dedekind zeta function is only the Dirichlet series, so the formal ERH quantifies over \emph{all} holomorphic continuations of it to $\C\setminus\{1\}$, and read in isolation it would be vacuous if no continuation existed. The development constructs the continuation, and we checked in Lean that the statement is not vacuous and, for fields in the lowest universe \lean{Type}, equivalent to the textbook ERH. The Hecke and Artin statements quantify only over fields and representation spaces in \lean{Type}. All of this is discussed in \cref{subsec:formaldetails,subsec:ourchecks}.

\subsection{What the Alp\"oge--Claude proof and its shortening claim}
Alp\"oge's development of 20 November 2026 \cite{Alpoge2026note} proves RH in Mathlib's formulation and the nonvanishing of Dirichlet $L$-functions for $\Re s>\frac12$ \cite[\S1]{Eto2026v1}; the shortened development of Sernau and collaborators \cite{GrhLean2026} proves the same, for all characters and for primitive ones \cite{Eto2026shortened} (\cref{tab:scope}). In this paper ``the Alp\"oge--Claude proof'' always means this November proof. On 7 December 2026 Alp\"oge announced further results obtained with Claude, including ERH \cite{AlpogeAnn}; the Lean statements are public \cite{AlpogeStatements}, but at the time of writing the proofs are not, and nothing we say concerns this announcement.

\begin{table}[ht]
\centering\small
\caption{Scope of the formal developments discussed in this paper.}\label{tab:scope}
\begin{tabular}{@{}lccc@{}}
\toprule
 & Alp\"oge--Claude & Sernau et al. & OpenAI\\
 & (Nov.\ 20) & (Nov.\ 25) & (Dec.\ 12)\\
\midrule
RH & yes & yes & yes\\
GRH, Dirichlet $L$-functions & yes & yes & yes (primitive $\chi$)\\
ERH, all number fields & --- & --- & yes\\
Finite-order Hecke $L$ & --- & --- & yes\\
Artin $L$ (zeros and poles in the strip) & --- & --- & yes\\
\bottomrule
\end{tabular}
\end{table}
\section{Divisibility, amplification and cost control revisited}\label{sec:principles}

\subsection{Chebyshev's principle}\label{subsec:chebyshev}
If $n\neq0$ is an integer and $p^{v_p}\mid n$ for all primes $p$, then
\begin{equation}\label{eq:chebyshev}
 \sum_pv_p\log p\ \le\ \log|n| .
\end{equation}
This is trivial, but it can be used in a nontrivial way. Find an integer that is known in advance to be divisible by many primes and whose size can be computed without knowing the primes. Then a lower bound for divisibility becomes an upper bound for a sum over primes. Chebyshev's choice $n=\binom{2N}{N}$ gives $\sum_{N<p\le2N}\log p\le N\log4$.

In our earlier expositions \cite{Eto2026v1,Eto2026shortened} we read the Alp\"oge--Claude proof and its shortening through this principle and organized them around three mechanisms. \emph{Divisibility} is an integral object whose divisibility by primes encodes the prime sum and whose size is computable independently. \emph{Amplification} is a way to count the gain $m$ times while paying the fixed cost once; the result is an inequality $m\cdot(\text{remainder})\le(\text{budget})$ with no factor $m$ on the right. \emph{Cost control} is a way to pay for the amplification. In the shortened proof, in our reading, each repetition costs roughly $m$, so the total cost is about $m^2$, and it must fit into a budget of size about $x$. Hence $m\asymp\sqrt x$, which is the critical line. These describe needs, not formal definitions; we use them as coordinates for comparing proofs.

\subsection{The one fact we need from analytic number theory}\label{subsec:explicit}
Let $\Lambda(n)=\log p$ if $n$ is a power of a prime $p$, and $\Lambda(n)=0$ otherwise. Riemann's explicit formula expresses the prime count through the zeros of $\zeta$:
\[
 \sum_{n\le x}\Lambda(n)=x-\sum_{\rho}\frac{x^\rho}{\rho}-\log2\pi-\tfrac12\log(1-x^{-2})\qquad(x>1,\ x\notin\Z),
\]
where $\rho$ runs over the nontrivial zeros, summed symmetrically. A zero $\rho=\beta+i\gamma$ thus contributes an oscillating term of size about $x^\beta/|\rho|$. Relative to the main term $x$, this is of size $x^{\beta-1}$.

Consequently RH is equivalent to $\sum_{n\le x}\Lambda(n)=x+O(x^{1/2+\varepsilon})$ for every $\varepsilon>0$. Since $\zeta$ has infinitely many zeros on the critical line, the square-root scale is natural. For $\zeta_K$ the explicit formula involves the zeros of $\zeta_K$; the prime sums in Frobenius classes used later are analysed through the Hecke $L$-functions of cyclic subextensions, and the smoothed windows of \cref{subsec:excess} need a separate argument.

Both proofs we compare exploit only a \emph{one-sided} consequence. In the Alp\"oge--Claude proof, a sufficiently good upper bound for a positive prime sum excludes zeros, by a classical argument of Landau. In the OpenAI proof, a zero off the line forces a \emph{lower} bound for a weighted prime sum, an excess (\cref{subsec:excess}).

\subsection{How the Alp\"oge--Claude proof meets the three needs}
A complete reconstruction of Alp\"oge's proof is given in the monograph \cite{Eto2026monograph}. We recall from \cite{Eto2026v1,Eto2026shortened} only what the comparison in \cref{sec:comparison} uses.

\emph{Divisibility.} Take an elliptic curve with complex multiplication by an imaginary quadratic field. At a prime $p$ inert in that field its formal group has height two, with logarithm $\sum_jp^{-j}X^{p^{2j}}$. The $a$-th derivatives of suitable theta functions are then divisible by $p$ to the power $\gamma_pa$, up to rounding, where $\gamma_p=p/(p^2-1)=\sum_{e\ \mathrm{odd}}p^{-e}$ is the odd part of Legendre's formula $v_p(a!)=\sum_{e\ge1}\lfloor a/p^e\rfloor$. For a height-one formal group, such as the multiplicative group, the denominators of the logarithm would consume all of $v_p(a!)$. Capping the number of derivatives turns the Legendre count into a smoothed prime sum, and Kronecker's limit formula matches the size of the object to it up to the last constant.

\emph{Amplification.} A tower of $m$ theta lifts on unitary groups repeats the same derivatives, hence the same divisibility, $m$ times. The level of the tower absorbs the per-lift constants once.

\emph{Cost control.} The lower bound for the size of integral objects requires projecting integral vectors onto the subspace of lifts, and projections create denominators. These are controlled by Galois cohomology: Tate--Shafarevich groups in the original development, and twists that shorten Selmer groups in the shortened one.

The three mechanisms meet in one inequality: a Gram determinant of lifted forms is bounded above via divisibility and amplification, and below via the product formula. In the shortened development the exponent $\frac12$ comes, in our reading, from the $m^2$ cost of the tower; in the original one the level $\sqrt x$ is set by analytic input on auxiliary characters, and the tower only brings a fixed cost of size $x/m$ down to that level \cite[\S2]{Eto2026v1}.

\subsection{The Stepanov--Bombieri model}\label{subsec:bombieri}
Alp\"oge \cite{Alpoge2026note} describes the theta lifts as analogous to multiplicity in Stepanov's method \cite{Stepanov1969}. OpenAI follows Stepanov's method in Bombieri's form \cite{Bombieri1973} closely \cite[\S2.2]{OAI-ERH}. We recall that form.

Let $\mathcal C$ be a smooth projective geometrically integral curve of genus $g$ over $\F_Q$, where $Q=r^2$, $r$ is a power of the characteristic and $r>(g+1)^2$. Let $P_\infty$ be a rational point and $N=\#\mathcal C(\F_Q)$. Write $L_j$ for the space of functions with poles only at $P_\infty$, of order at most $j$, and put $a=r-1$, $b=r+2g$. Since Frobenius is an automorphism of $\F_Q$, the $r$-th powers $u^r$ with $u\in L_a$ form an $\F_Q$-space $U$. For $\tau=\sum_iu_i^r\otimes v_i$ in $U\otimes L_b$ consider $\Phi(\tau)=\sum_iu_i^rv_i^Q$ and $\Psi(\tau)=\sum_iu_i^rv_i\in L_{ar+b}=L_{Q+2g}$.

\emph{Frobenius and vanishing with multiplicity.} At a rational point $P\neq P_\infty$ we have $v(P)^Q=v(P)$, so $\Phi(\tau)$ and $\Psi(\tau)$ take the same value at $P$. By Riemann--Roch, $U\otimes L_b$ is larger than $L_{Q+2g}$ by at least $r-(g+1)^2>0$ dimensions, so $\Psi$ has a nonzero element $\tau$ in its kernel. Put
\[
 f=\Phi(\tau)=\sum_iu_i^rv_i^Q=\Bigl(\sum_iu_iv_i^r\Bigr)^r ,
\]
where the last equality uses $Q=r\cdot r$ and the additivity of the $r$-th power in characteristic dividing $r$. Then $f(P)=\Psi(\tau)(P)=0$ at every rational $P\neq P_\infty$, and since $f$ is an $r$-th power it vanishes to order at least $r$ there.

\emph{Nonvanishing.} $\Phi$ is injective. Choose bases of $L_a$ and $L_b$ with distinct pole orders. If $u,v$ have pole orders $i,j$, then $u^rv^Q$ has pole order $ri+Qj$, and $0\le ri\le ar<Q$ determines $(i,j)$. Hence $f\neq0$. \emph{Zeros against poles.} The pole order of $f$ is at most $ar+bQ$, so $r(N-1)\le ar+bQ$, i.e.\ $N\le Q+(2g+1)\sqrt Q$. We rechecked this arithmetic. The bound has the optimal exponent $\frac12$, but its constant $2g+1$ is not Weil's $2g$.

In the language of the three mechanisms, Frobenius gives \emph{divisibility} (vanishing at the rational points), additivity of the $r$-th power gives \emph{amplification} (multiplicity $r$), and the pole order $ar+bQ$ is the \emph{cost}, with $r\cdot r\lesssim Q$ giving the square root. A fourth ingredient is easily overlooked: \emph{nonvanishing}, since the zero function vanishes to every order. In the Alp\"oge--Claude proof nonvanishing is part of the lower bound for an integral object. We shall see that in the OpenAI proof it becomes the central, separately proved, quantitative statement.
\section{From rank to placed tensors}\label{sec:tensors}

This section explains why the OpenAI proof replaces a single auxiliary number by a tensor whose indices are placed in the plane, and what quantity it then measures. The material is taken from \cite[\S\S1.2, 2.1, 2.4, 4.2]{OAI-ERH} and \cite{OAI-EUC}. Some examples are adapted from the cited papers. The numerical checks, the label-rank discussion and the remaining examples are ours. Read backwards from ERH, each concept of this section and the next answers an obstacle met by the previous one (\cref{fig:chain}). An excess of primes must be amplified, integer powers give no gain, and so a richer auxiliary object is needed; positions separate shared from separate information; and the functionals $H$, $\mathcal P$ and $J$, tied together by the product formula, measure information, divisibility at each prime and nondegeneracy at the auxiliary prime $q$. The first steps follow the order of the outline in \cite[\S\S1.2, 2]{OAI-ERH}. Their presentation as a chain of obstacles, in particular the place of $J$ in it, is our reading.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
 st/.style={rectangle,rounded corners=2pt,draw=ink!45,fill=ink!3,align=center,text width=3.2cm,minimum height=.8cm,execute at begin node={\hyphenpenalty=10000},inner sep=3pt},
 ar/.style={st,draw=tealblue,fill=tealblue!6},
 jr/.style={st,draw=rust,fill=rust!6},
 ob/.style={align=center,text width=3.6cm,execute at begin node={\hyphenpenalty=10000},text=ink!75,font=\footnotesize\itshape},
 e/.style={-{Stealth[length=1.8mm]},draw=ink!70}]
 \foreach \x/\n/\o/\c in {0/a1/{an excess of primes must be amplified}/{multiplicity, as in Stepanov--Bombieri},
   4/a2/{divisibility at every prime at once}/{one determinant for all primes},
   8/a3/{one number is too poor: $n\mapsto n^m$ scales both sides}/{matrices and tensors; rank as information},
   12/a4/{$y=w+z$: summands together or apart?}/{positions of the legs}}{
  \node[st] (\n) at (\x,0) {\c};
  \node[ob,above=1pt] at (\n.north) {\o};}
 \foreach \x/\n/\o/\c/\s in {12/b1/{information and its cost as one number}/{geometric functional $H$}/ar,
   8/b2/{divisibility hidden in units}/{local functionals $\mathcal P$ at $p$}/ar,
   4/b3/{local gains against one global size}/{tensor product formula}/ar,
   0/b4/{nondegeneracy at the auxiliary prime $q$}/{residue functional $J$}/jr}{
  \node[\s] (\n) at (\x,-1.55) {\c};
  \node[ob,below=1pt] at (\n.south) {\o};}
 \draw[e] (a1)--(a2); \draw[e] (a2)--(a3); \draw[e] (a3)--(a4); \draw[e] (a4)--(b1);
 \draw[e] (b1)--(b2); \draw[e] (b2)--(b3); \draw[e] (b3)--(b4);
\end{tikzpicture}
\caption{Working backwards from ERH. Each obstacle (italic) calls for a new concept. The upper row is \cref{sec:principles} and \cref{subsec:vandermonde,subsec:labelrank,subsec:positions}; the lower row, the ledger of arithmetic tensor geometry, is \cref{subsec:H,subsec:temperature} and \cref{sec:atg}. The layers of the theory are shown in \cref{fig:layers}, the three functionals on one tensor in \cref{fig:primes}.}\label{fig:chain}
\end{figure}

\subsection{One determinant for all primes}\label{subsec:vandermonde}
Fix distinct integers $y_0,\dots,y_M\in[0,Y]$ and form the Vandermonde determinant
\[
 n=\det\bigl(y_i^{\,j}\bigr)_{0\le i,j\le M}=\prod_{i<j}(y_j-y_i)\neq0 .
\]
Fix a prime $p$. In column $j=kp+s$ ($0\le s<p$) replace the polynomial $Y^j$ by $Y^s(Y^p-Y)^k$. The new polynomial is again monic of degree $j$, so the change of basis is unitriangular and $n$ is unchanged. By Fermat's little theorem every entry of the new column $j$ is divisible by $p^k$. These changes of basis may be made \emph{separately at each prime}, while $|n|$ is bounded once and for all by $|y_j-y_i|\le Y$. Therefore
\begin{equation}\label{eq:vandermonde}
 \sum_{p\le M}\Bigl(\sum_{j=1}^M\Bigl\lfloor\frac jp\Bigr\rfloor\Bigr)\log p\ \le\ \log|n|\ \le\ \binom{M+1}2\log Y .
\end{equation}
Divide by $\binom{M+1}2=1+2+\dots+M$. The coefficient of $\log p$ then lies between $1/p-2/(M+1)$ and $1/p$. Take $y_i=i$, so $Y=M$, and bound the rounding loss $\frac2{M+1}\sum_{p\le M}\log p$ by Chebyshev's estimate $\sum_{p\le M}\log p=O(M)$. The result is Mertens' bound $\sum_{p\le M}(\log p)/p\le\log M+O(1)$ \cite[\S1.2]{OAI-ERH}.

Two lessons carry over to the whole proof. First, a single object can be ``divisible'' at every prime at once, because the bookkeeping at $p$ is done after a $p$-adically invertible change of basis that depends on $p$. Second, multiplicity cannot be obtained by brute force: replacing $n$ by $n^m$ multiplies both sides of \eqref{eq:vandermonde} by $m$.

\subsection{Rank as a measure of information}\label{subsec:labelrank}
Let $i$ run over a finite set and let $y$ be a function of $i$. The \emph{label matrix} $\sum_ie_i\otimes e_{y(i)}$ has one $1$ in each row, so its rank is the number of distinct values of $y$. This is the rank of the Vandermonde-type matrix $(y(i)^j)_{i,\,0\le j<V}$ when $V$ is at least the number of values: Lagrange interpolation is an invertible change of columns that turns the row of powers $(1,y,y^2,\dots)$ into the basis vector $e_y$.

If several functions are used together as one column label, the rank counts the distinct tuples of values. Appending a function $y$ to a label increases the rank exactly when two rows with the same label have different values of $y$ \cite[\S2.4]{OAI-ERH}.

\begin{example}[The increase in rank as ``nonvanishing'']\label{ex:labelrank}
Write $y=u+q^mv$ with $0\le u<q^m$ and $0\le v<q$. Let $b$ be a further digit varying independently, and take one row for each triple $(u,v,b)$. We compare two choices of an auxiliary residue $c$. Appending first $c$ and then $y$ to the label $u$ gives the ranks
\begin{center}
\begin{tabular}{c|ccc}
 & $u$ & $(u,c)$ & $(u,c,y)$\\\hline
 $c=v$ & $q^m$ & $q^{m+1}$ & $q^{m+1}$\\
 $c=(v-b)\bmod q$ & $q^m$ & $q^{m+1}$ & $q^{m+2}$
\end{tabular}
\end{center}
In the first row $u$ and $c$ determine $y$. In the second, for fixed $(u,c)$ every $v$ is possible (take $b=v-c$), so reading $y$ multiplies the rank by $q$ \cite[(2.5)]{OAI-ERH}. (We verified the table by brute force for $(q,m)=(3,1),(5,2)$.)

This factor $q$ is the prototype of what replaces Bombieri's ``$f\neq0$''. In \cref{sec:architecture}, $u$ will be information already held, $c$ a residue copy paid for by an explicit allowance, and $y$ an exact output. The factor $q$ in the last column is what the excess per output $e(T)$ measures, with a geometric functional in place of the rank.
\end{example}

\subsection{From matrices to tensors, and why positions matter}\label{subsec:positions}
With several functions $f_1,\dots,f_a$ of $i$ one keeps a separate index for each:
\[
 T=\sum_ie_i\otimes e_{f_1(i)}\otimes\cdots\otimes e_{f_a(i)} .
\]
Appending $e_{y(i)}$ to each summand is called \emph{copying} $y$. The first index $e_i$, the \emph{full label}, determines every function of $i$.

The difficulty met by the proof is this. In \cref{sec:architecture} an integer output $y$ is written as a sum $y=w+z$ of two summands with different arithmetic properties. If the pair $(w,z)$ is used as one label, nothing can be gained by appending $y$, since the pair already determines it. We must distinguish having the summands \emph{together} from having them \emph{separately}.

This is done by assigning to each tensor index, or \emph{leg}, a point of the plane $\R^2$. Legs at the same point are grouped: they are tensored into one local space. A \emph{tensor restriction} applies one linear map to each group, i.e.\ one map per point \cite[\S\S1.1, 3.1]{OAI-ATG}. If $w$ and $z$ sit at one point, a single linear map sends $e_{(w,z)}$ to $e_{(w,z,w+z)}$, so this way of appending $y$ is free. If they sit at different points, no local map acts on both summand labels, and this way of appending $y$ is unavailable (\cref{fig:placements}). Whether $y$ can be copied, and at what cost, then depends on where the copy is placed. For example, it is free at the point of the full label $e_i$, which determines $y$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}
  \fill[ink] (0,0) circle(2pt) node[below=3pt]{$i$};
  \fill[tealblue] (2,0) circle(2pt) node[below=3pt]{$(w,z)$};
  \draw[ink!50] (0,0)--(2,0);
  \node at (1,-1.1) {one point for $w,z$: appending $w+z$ there is free};
 \end{scope}
 \begin{scope}[xshift=7.2cm]
  \fill[ink] (0,0) circle(2pt) node[below=3pt]{$i$};
  \fill[tealblue] (2,0.7) circle(2pt) node[right=2pt]{$w$};
  \fill[tealblue] (2,-0.7) circle(2pt) node[right=2pt]{$z$};
  \draw[ink!50] (0,0)--(2,0.7) (0,0)--(2,-0.7);
  \fill[rust] (3.2,0) circle(2pt) node[right=2pt]{$y=w+z$?};
  \node at (1.4,-1.4) {separate points: no local map sees both};
 \end{scope}
\end{tikzpicture}
\caption{The same data with the summand labels grouped (left) and separated (right). A tensor restriction acts by one linear map per point, so information carried by legs at different points can be combined only at a cost that depends on their geometry.}\label{fig:placements}
\end{figure}

To turn this qualitative distinction into an inequality we need a number attached to every placed tensor.

\subsection{The geometric functional}\label{subsec:H}
Let $k$ be a field. A \emph{placed tensor} is a tensor $T\in\bigotimes_ik^{r_i}$ together with a point $x_i\in\R^2$ for each leg. For a finite set $S\subset\R^2$ and a direction $P$ in the unit circle, let $h_S(P)=\max_{x\in S}x\cdot P$ be the support function. Put
\[
 W(S)=\int_{S^1}h_S(P)\,d\mu(P)=\sqrt{2\pi}\;\mathbb E\max_{x\in S}\langle g,x\rangle ,
\]
where $d\mu$ is half the arc length and $g$ is a standard Gaussian vector \cite[\S4.2]{OAI-ERH}.

This is the \emph{mean width}, normalized so that a segment has width equal to its length. With the usual normalization of convex geometry, a planar convex body has mean width perimeter$/\pi$ \cite{Schneider}. Here $W(S)$ is half the perimeter of the convex hull of $S$. A segment counts as a degenerate hull, whose perimeter is twice its length. Thus $W(\{x,y\})=|x-y|$, and $W(S)=\frac32$ for a unit equilateral triangle.

A \emph{wire} is a matrix $\sum_{s\le N}e_s\otimes e_s$ with its two legs at two points. A \emph{shared label} (``diagonal'') is $D_S(N)=\sum_{s\le N}\bigotimes_{x\in S}e_s$, with one leg at each point of $S$.

\begin{definition}[{Geometric tensor functional \cite[\S4.2]{OAI-ERH}; cf.\ \cite{OAI-EUC}}]\label{def:H}
A geometric tensor functional over $k$ assigns to every placed tensor a value in $\R\cup\{-\infty\}$, with:
\begin{enumerate}[label=(H\arabic*)]
\item $H(T)=-\infty$ iff $T=0$; and $H(cT)=H(T)$ for $c\in k^\times$;
\item $H(T\otimes U)=H(T)+H(U)$, where the legs of $T$ and $U$ keep their positions, and legs at a common point are grouped;
\item $H$ does not increase under tensor restriction (one linear map per point);
\item $H$ is homogeneous of degree one under dilations $x\mapsto tx$ ($t>0$) of all positions;
\item \emph{direct sums}: let $S$ be a finite set containing all leg positions. Suppose that at each $x\in S$ the grouped local space decomposes as $V_x=\bigoplus_jV_x^{(j)}$ and $T_j\in\bigotimes_xV_x^{(j)}$. Then
\[
 H\Bigl(\sum_jT_j\Bigr)=\soft_{W(S)}\bigl(H(T_j)\bigr)_j:=W(S)\log\sum_je^{H(T_j)/W(S)} .
\]
\end{enumerate}
\end{definition}

The \emph{cost} of an operation, such as copying a value to a new point, is the increase of $H$ it causes. The last axiom is the heart of the matter. A direct sum of $N$ copies of the scalar $1$ is the shared label $D_S(N)$, so (H5) gives
\begin{equation}\label{eq:sharedlabel}
 H\bigl(D_S(N)\bigr)=W(S)\log N .
\end{equation}
So $H$ is a \emph{soft logarithmic rank whose temperature is the spread of the legs}. When all legs sit at one point, $W=0$, the soft maximum becomes a maximum, and $H=0$ for every nonzero tensor. When two legs are at distance $1$, $H$ of a matrix is the logarithm of its rank:

\begin{example}[Matrices]\label{ex:rank}
Let $M$ be a matrix of rank $r$ with its two legs at distance $\ell$. Row and column operations (one map at each point) take $M$ to $I_r$ and back, so $H(M)=H(I_r)$ by (H3). Now $I_r=D_{\{x,y\}}(r)$, so $H(M)=\ell\log r$ by \eqref{eq:sharedlabel}.
\end{example}

\subsection{Why log-sum-exp, and why the mean width}\label{subsec:temperature}
\emph{Log-sum-exp.} Strassen's \emph{asymptotic spectrum} \cite{Strassen1988} consists of the real functions $F\ge0$ on tensors that are monotone under restriction, multiplicative under $\otimes$ and additive under direct sums, normalized so that $F(D(N))=N$. If $F$ is such a function and $\tau>0$, then $H=\tau\log F$ is additive under $\otimes$, and on direct sums it is exactly $\tau\log\sum_je^{H(T_j)/\tau}$: taking logarithms turns additivity on direct sums into log-sum-exp. Strassen proved that these functions form a compact space which detects asymptotic restriction exactly. One tensor is an asymptotic restriction of another if and only if every spectral point takes a value on it no larger than on the other, and the asymptotic rank is the maximum over the spectrum \cite[(1.10), (1.13) and Cor.~2.6]{Strassen1988}; see \cite{WZ2026} for a modern account. (Strassen works with $3$-tensors; the theory extends verbatim to any number of legs \cite{CVZ2023,WZ2026}.) For a fixed finite set $S$ of positions of positive diameter, $T\mapsto e^{H(T)/W(S)}$ is such a spectral point \cite[\S4.2]{OAI-ERH}. Strassen's axioms explain the log-sum-exp form, but they neither select a spectral point nor determine the temperature from the wire normalization.

\emph{The temperature is constrained.} Write $\tau(S)$ for the temperature, $H(D_S(N))=\tau(S)\log N$, normalize so that a unit wire has $\tau=1$, and let $S=\{a,b,c\}$ be a unit equilateral triangle. Merging the wires $a$--$b$ and $a$--$c$ by the map $e_s\otimes e_t\mapsto\delta_{st}e_s$ at $a$ yields $D_S(N)$, so $\tau\le2$. The tensor $\langle h,h,h\rangle$ of $h\times h$ matrix multiplication is a product of three wires of size $h$, of value $3\log h$, and Strassen showed that it \emph{degenerates} to a shared label of size $r=\lceil\frac34h^2\rceil$ \cite[Thm.~6.6 and (6.6)]{Strassen1987}. Over any field a degeneration gives restrictions $D(r)^{\otimes N}\le D(cN^2)\otimes\langle h,h,h\rangle^{\otimes N}$ for a constant $c$ \cite[Prop.~5.10]{Strassen1987}; over an infinite field one may instead use the closure lemma \cite[Lemma~2.1]{OAI-EUC}. Taking $H$, dividing by $N$ and letting $N$ and then $h$ tend to infinity gives $\tau\le\frac32$. In the other direction, Strassen's algorithm with $7$ multiplications \cite{Strassen1969} exhibits $\langle2,2,2\rangle$ as a restriction of $D_S(7)$, so $3\log2\le\tau\log7$. (The exponent $\omega$ of matrix multiplication improves this to $\tau\ge3/\omega>1.26$.) Thus
\[
 1.0686\approx\frac{3\log2}{\log7}\ \le\ \tau\ \le\ \frac32 ,
\]
and the temperature cannot be the diameter $1$ (\cref{fig:temperature}). The half-perimeter $W=\frac32$ is the largest value allowed by these classical facts, and it is in fact forced. In the Euclidean tensor geometry of \cite{OAI-EUC}, consider a \emph{Euclidean system}: a compatible family of such log-sum-exp functionals on all finite sets of positions in a Euclidean plane, in which every wire costs its length. In every such system the temperature is $\tau(S)=W(S)$ \cite[Thm.~5.3]{OAI-EUC}. The value built into (H5) is therefore not a choice but the only one compatible with wires costing their length. The proof combines a Behrend-type upper bound for triangles with convexity, subadditivity and additivity of the temperature in the positions. Once $\tau=\frac32$ is known the argument can be run backwards \cite[\S2.4]{OAI-ERH}: a bilinear algorithm with $R$ products exhibits $\langle s,s,s\rangle$, of value $3\log s$, as a restriction of $D_S(R)$, of value $\frac32\log R$, so $R\ge s^2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
  capt/.style={align=center}]
 \begin{scope}
  \coordinate (a) at (0,0); \coordinate (b) at (1.6,0); \coordinate (c) at (0.8,1.386);
  \draw[ink!25,dashed] (b)--(c);
  \draw[rust,line width=1.1pt] (a)--(b) (a)--(c);
  \foreach \p/\n/\pos in {a/a/below left,b/b/below right,c/c/above} \fill[ink] (\p) circle(1.6pt) node[\pos]{$\n$};
  \node[capt] at (0.8,-0.85) {two wires merged at $a$:\\ $\tau\le2$};
 \end{scope}
 \begin{scope}[xshift=4.3cm]
  \coordinate (a) at (0,0); \coordinate (b) at (1.6,0); \coordinate (c) at (0.8,1.386);
  \fill[tealblue!12] (a)--(b)--(c)--cycle;
  \draw[tealblue,line width=1.1pt] (a)--(b)--(c)--cycle;
  \foreach \p in {a,b,c} \fill[ink] (\p) circle(1.6pt);
  \node[capt] at (0.8,-0.85) {one label on all three:\\ $\tau=W=\frac32$};
 \end{scope}
 \begin{scope}[xshift=8.6cm]
  \coordinate (a) at (0,0); \coordinate (b) at (1.6,0); \coordinate (c) at (0.8,1.386);
  \draw[ink!70,line width=1.1pt] (a)--(b)--(c)--cycle;
  \foreach \p in {a,b,c} \fill[ink] (\p) circle(1.6pt);
  \node[capt] at (0.8,-0.85) {matrix multiplication:\\ $\langle2,2,2\rangle\le D(7)$ gives $\tau\ge\frac{3\log2}{\log7}$;\\ $\langle h,h,h\rangle$ degenerates to $D(\lceil\frac34h^2\rceil)$:\\ $\tau\le\frac32$};
 \end{scope}
 \begin{scope}[yshift=-2.55cm]
  \draw[-{Stealth},ink!70] (0.6,0)--(7.4,0) node[right]{$\tau(\triangle)$};
  \fill[ink!10] (3.7,-0.07) rectangle (6.2,0.07);
  \fill[tealblue!35] (1.543,-0.07) rectangle (3.7,0.07);
  \foreach \x in {1.2,3.7,6.2} \draw (\x,0.1)--(\x,-0.1);
  \node[below] at (1.2,-0.1) {$1$};
  \node[below] at (3.7,-0.1) {$\frac32$};
  \node[below] at (6.2,-0.1) {$2$};
  \draw[ink!60] (1.543,0.1)--(1.543,0.45) node[above]{$1.0686$};
  
  \fill[tealblue] (3.7,0) circle(2.2pt);
  \node[above,text=tealblue] at (3.7,0.12) {$W$};
  \node[text=tealblue!80!black,font=\footnotesize] at (2.3,-1.0) {allowed: $[\frac{3\log2}{\log7},\frac32]$};
  \node[text=ink!70,font=\footnotesize] at (5.9,-1.0) {excluded (Strassen 1987)};
  \node[text=ink!70,font=\footnotesize,anchor=east] at (0.95,0.28) {excl.\ (1969)};
 \end{scope}
\end{tikzpicture}
\caption{The temperature $\tau$ of a label shared by the vertices of a unit triangle, normalized so that a unit wire has $\tau=1$. The classical restrictions and degenerations of \cref{subsec:temperature} confine $\tau$ to $[3\log2/\log7,\frac32]$, so it cannot be the diameter. The actual value is the half-perimeter $\frac32$ \cite[Thm.~5.3]{OAI-EUC}.}\label{fig:temperature}
\end{figure}

\emph{The operational meaning.} The cost of copying an $N$-valued label, held at the points of $S$, to a new point $x$ is at most $(W(S\cup\{x\})-W(S))\log N$ \cite[Lemma~6.1]{OAI-ERH}, \cite[Prop.~5.2]{OAI-EUC}. In terms of support functions,
\begin{equation}\label{eq:reveal}
 W(S\cup\{x\})-W(S)=\int\bigl(x\cdot P-h_S(P)\bigr)_+\,d\mu(P).
\end{equation}
Only directions $P$ in which the new point sticks out of the convex hull of $S$ contribute; a point inside the hull is copied for free. This direction-by-direction bookkeeping is what the proof exploits. Existence is a separate matter: such functionals exist over every field, wires cost their Euclidean length, and the spectral points on all finite sets of positions are compatible \cite[Thm.~1.1]{OAI-EUC}.

The following example returns to the summands of \cref{fig:placements}. It will reappear in \cref{subsec:pressure} as the simplest read.

\begin{example}[Two summands at two points]\label{ex:holding}
Let $w,z$ range over $\Z/2$ and put the legs of $T=\sum_{w,z}e_{(w,z)}\otimes e_w\otimes e_z$ at $O$, $x_w=(1,0)$ and $x_z=(0,1)$. Then $T=D_{\{O,x_w\}}(2)\otimes D_{\{O,x_z\}}(2)$, so $H(T)=2\log2$ by (H2). If instead $z=w$, the tensor is the shared label $D_S(2)$ on $S=\{O,x_w,x_z\}$, and $H=W(S)\log2=(1+\frac1{\sqrt2})\log2$ by \eqref{eq:sharedlabel}. A bit read at three points is cheaper than two independent bits, because the third reader pays only the increase of the half-perimeter. In the same way a bit shared by three legs costs $\log2$ at $0,\frac12,1$ on a line, where the middle copy is free, and $\frac32\log2$ on a unit equilateral triangle, against $3\log2$ for three independent wires.

The sum $y=w+z$ is \emph{held} at $O$, since the full label determines it, but at neither of the other legs. Copying $y$ to $O$ costs nothing, and copying it to a point $x$ costs at most $|x|\log2$ by \eqref{eq:reveal} with $S=\{O\}$; this upper bound need not be optimal. The difference $(1-\frac1{\sqrt2})\log2$ between the fresh and the constrained tensor is the information that the separately placed summands carry about their sum, measured against the constrained case $y=0$.
\end{example}
\section{Arithmetic tensor geometry}\label{sec:atg}

The functional $H$ of \cref{sec:tensors} lives in characteristic zero and knows nothing about primes. \emph{Arithmetic tensor geometry} adds functionals at the finite places and a product formula that ties them to $H$ and to archimedean size. In the end one placed tensor carries three kinds of measurement (\cref{fig:primes}): $H$ in characteristic $0$; functionals $\mathcal P$ at the counted primes $p$, linked to $H$ and to the archimedean size by a product formula; and a functional $J$ over the residue field $\F_q$ at a fixed prime $q$, bounded by $H$. We follow \cite[\S\S2.5, 4]{OAI-ERH}, which takes its input from \cite[Thm.~A.1]{OAI-ADL}.\footnote{In the bibliography of \cite{OAI-ERH} the label [ATG] denotes \emph{Arithmetic tensor geometry} \cite{OAI-ATG}, and the label [ACH] denotes \emph{Adelic comparison for tensors and Hodge filtrations} \cite{OAI-ADL}. The tensor product formula comes from Theorem~A.1 of the latter.}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 fn/.style={rectangle,rounded corners=2pt,draw=ink!60,fill=ink!3,align=center,minimum width=3.0cm,minimum height=1cm},
 e/.style={-{Stealth[length=2mm]},draw=ink!80}]
 \node[fn] (H) at (0,0) {$H$\\ characteristic $0$};
 \node[fn,draw=tealblue,fill=tealblue!6] (P) at (5.4,1.1) {$\mathcal P$ at a counted\\ prime $p$};
 \node[fn,draw=rust,fill=rust!6] (J) at (5.4,-1.1) {$J$ over $\F_q$\\ (via $\mathcal P$ at $q$)};
 \draw[e] (P.west)--(H.north east);
 \node[font=\footnotesize,anchor=east] at (3.75,1.5) {local bound $\mathcal P_p\le H+\lambda\log\|T\|_p$};
 \draw[e] (J.west)--(H.south east);
 \node[font=\footnotesize,anchor=east] at (3.75,-1.5) {$J(\overline T)\le H(T)$};
 \node[align=left,text width=4.2cm,font=\footnotesize] at (9.6,1.1) {Frobenius at $p$: $z^p\equiv z$ gives \emph{tags} (divisibility), weight $d_p\log p$};
 \node[align=left,text width=4.2cm,font=\footnotesize] at (9.6,-1.1) {Frobenius at $q$: $b^m\equiv b$ gives \emph{multiplicity} $m$; exact digits beyond $q^m$ give the gain};
\end{tikzpicture}
\caption{One tensor, three kinds of measurement. Summed over the primes $p$, the savings $H-B_p$ are bounded by the archimedean size (the product formula). Divisibility is measured at the varying primes $p$ of a window. Multiplicity is created, and the gain measured, at the fixed prime $q$.}\label{fig:primes}
\end{figure}

\subsection{Functionals at a finite place}\label{subsec:Pfinite}
Let $F$ be a number field, $v\mid p$ a finite place with the absolute value $|\cdot|_v$ extending the usual $p$-adic one (so $|p|_v=p^{-1}$; the local degrees enter only through the weights $n_v$ below), and $\lambda>0$. The parameter $\lambda$ is an exchange rate between information and size. Only ratios matter, and over $\Q$ one may take $\lambda=1$. Write $\|T\|_v=\max_x|T_x|_v$ for the largest entry of a tensor.

A \emph{tensor functional at $(v,\lambda)$} \cite[\S4.2]{OAI-ERH} is a function $\mathcal P$ on placed tensors over $F$ (or over $F_v$) that obeys (H1)--(H3) and (H5) with three changes:
\begin{enumerate}[label=(P\arabic*)]
\item scalars are not free: $\mathcal P(cT)=\lambda\log|c|_v+\mathcal P(T)$;
\item only \emph{integral} local maps (entries in $\OO_v$) are required not to increase $\mathcal P$;
\item there is no dilation law (H4).
\end{enumerate}
In addition one requires
\[
 \mathcal P(T)\le H(T)+\lambda\log\|T\|_v .
\]
When all legs coincide, $\mathcal P(T)=\lambda\log\|T\|_v$, which need not vanish. Integral changes of basis with integral inverses preserve $\mathcal P$, so $\mathcal P$ is sensitive to congruences between rows. It sees more than the greatest common divisor of the entries.

\begin{example}[Hidden divisibility]\label{ex:padic}
Let $U=\begin{pmatrix}1&1\\1&1+p\end{pmatrix}$ with its two legs at distance $1$, and $\lambda=1$. Since $\det U=p\neq0$, $H(U)=\log2$ (\cref{ex:rank}). Every entry is a $p$-adic unit. But subtracting the first row from the second and then the first column from the second gives $\operatorname{diag}(1,p)$. These are integral operations with integral inverses. This is a direct sum of the scalars $1$ and $p$, with $\mathcal P$-values $0$ and $\log|p|_p=-\log p$. The direct-sum rule with $W=1$ gives
\[
 \mathcal P(U)=\log\bigl(1+e^{-\log p}\bigr)=\log(1+p^{-1})<\log2=H(U)
\]
\cite[\S2.5]{OAI-ERH}. At a prime $\ell\neq p$, $\det U$ is an $\ell$-adic unit, so $U$ is integrally equivalent to $I_2$ and $\mathcal P(U)=\log2$. The ``saving'' $H(U)-\mathcal P(U)$ is positive exactly at $p$, although no entry of $U$ is divisible by $p$.
\end{example}

\begin{example}[Smith normal form]\label{ex:smith}
More generally, let $M$ be an integer matrix of rank $r$ with legs at distance $1$, and $\lambda=1$. Over $\Z_p$, $M$ is integrally equivalent to $\operatorname{diag}(p^{a_1},\dots,p^{a_r})$, where the $p^{a_i}$ are the $p$-parts of its elementary divisors. The same computation gives
\[
 \mathcal P(M)=\log\sum_{i=1}^rp^{-a_i},\qquad H(M)-\mathcal P(M)=\log\frac{r}{\sum_ip^{-a_i}} .
\]
The gcd of the entries sees only the first elementary divisor, $p^{a_{\min}}$ with $a_{\min}=\min_ia_i$. $\mathcal P$ sees all of them. Splitting off the ordinary scalar divisibility,
\[
 H(M)-\mathcal P(M)=a_{\min}\log p+\log\frac{r}{\sum_ip^{-(a_i-a_{\min})}},\qquad 0\le\log\frac{r}{\sum_ip^{-(a_i-a_{\min})}}\le\log r .
\]
The first term is the divisibility of all entries by $p^{a_{\min}}$. It can be arbitrarily large: for $M=p^aI_r$ one gets $H(M)-\mathcal P(M)=a\log p$. The second term is the \emph{hidden} divisibility, not visible in the entries: it measures the spread of the elementary-divisor valuations beyond their minimum. (For full-rank square $M$, the product of \emph{all} elementary divisors is the $p$-part of $\det M$.) It is measured softly: at each prime it is at most $\log r$.
\end{example}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  note/.style={font=\footnotesize,align=center,text=ink!80}]
 \node (U) at (0,0) {$U=\begin{pmatrix}1&1\\1&1+p\end{pmatrix}$};
 \node (D) at (8.2,0) {$\begin{pmatrix}1&0\\0&p\end{pmatrix}=1\oplus p$};
 \draw[-{Stealth[length=2mm]},rust,semithick] (2.0,0)--(6.3,0);
 \node[font=\footnotesize,text=rust,align=center,above] at (4.15,0.05) {integral row and column\\ operations};
 \node[font=\footnotesize,text=rust,below] at (4.15,-0.05) {(invertible over $\Z_p$)};
 \node[note] at (0,-1.3) {every entry is a $p$-adic unit:\\ the gcd of the entries sees nothing};
 \node[note] at (8.2,-1.3) {$\mathcal P=\soft_1(0,-\log p)=\log(1+p^{-1})$\\ $<H=\log2$};
 \node[note,text=tealblue] at (4.15,-1.3) {legs at distance $1$:\\ \tikz{\fill[tealblue] (0,0) circle(1.6pt) (0.8,0) circle(1.6pt); \draw[tealblue,semithick] (0,0)--(0.8,0);}};
\end{tikzpicture}
\caption{Hidden divisibility (\cref{ex:padic}). The two rows of $U$ agree modulo $p$. A local functional at $p$ is unchanged by integral changes of basis with integral inverses, so it can reduce $U$ to $\operatorname{diag}(1,p)$ and see the factor $p$. In general it sees all the elementary divisors (\cref{ex:smith}).}\label{fig:hidden}
\end{figure}

\subsection{The tensor product formula}\label{subsec:pf}
For a tensor $T$ over $F$, let $B_v(T)$ be the supremum of $\mathcal P(T)$ over \emph{all} tensor functionals at $(v,\lambda)$ that satisfy $\mathcal P(U)\le H(U)+\lambda\log\|U\|_v$ for every nonzero $U$ over $F$, with the $H$ of the next theorem. Put $n_v=[F_v:\Q_{p}]/[F:\Q]$ for $v\mid p$, and $n_v=[F_v:\R]/[F:\Q]$ for $v\mid\infty$.

\begin{theorem}[{Adelic comparison \cite[Thm.~4.2]{OAI-ERH}, from \cite[Thm.~A.1]{OAI-ADL}}]\label{thm:pf}
There is a geometric tensor functional $H$ on placed tensors over $\overline\Q$ with the following property. For every number field $F\subset\overline\Q$, every $\lambda>0$ and every finite place $v$ of $F$ there are tensor functionals at $(v,\lambda)$. Moreover, for every nonzero placed tensor $T$ over $F$,
\begin{equation}\label{eq:pf}
 0\ \le\ \sum_{v\nmid\infty}n_v\bigl(B_v(T)-H(T)\bigr)+\lambda\sum_{v\mid\infty}n_v\log\|T\|_{v,2},
\end{equation}
where $\|T\|_{v,2}$ at an infinite place is the Euclidean norm of the entries.
\end{theorem}

For integral $T$ every finite-place term $H(T)-B_v(T)$ is $\ge0$. For integral $T$ over $\Q$ and $\lambda=1$, \eqref{eq:pf} reads
\begin{equation}\label{eq:pfQ}
 0\ \le\ \sum_p\bigl(H(T)-B_p(T)\bigr)\ \le\ \log\|T\|_2 .
\end{equation}
The total hidden divisibility at all primes is paid for by archimedean size, exactly as in Chebyshev's principle \eqref{eq:chebyshev}. The same structure, local size at all places balanced against a global quantity, is that of the product formula and of heights in Diophantine geometry \cite{BombieriGubler}.

\begin{example}[The classical shadow]\label{ex:integer}
If $T=n$ is a nonzero integer (no legs), then $H(n)=0$ and $B_p(n)=\log|n|_p=-v_p(n)\log p$. So \eqref{eq:pfQ} reads $\sum_pv_p(n)\log p\le\log|n|$, which holds with equality, the product formula $|n|\prod_p|n|_p=1$. If all legs of $T$ sit at one point, \eqref{eq:pf} becomes the nonnegativity of the height of the coefficient vector of $T$.

For tensors with separated legs \eqref{eq:pfQ} is in general strict: for $U$ of \cref{ex:padic} the middle term is $\log\frac{2p}{p+1}$, while $\log\|U\|_2=\frac12\log(3+(1+p)^2)$.
\end{example}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.2cm,y=1cm,font=\footnotesize]
 \node[anchor=east] at (-0.1,0.25) {$T=12$:\quad savings};
 \fill[tealblue!35] (0,0) rectangle (1.3863,0.5); \node at (0.693,0.25) {$p=2$: $2\log2$};
 \fill[tealblue!60] (1.3863,0) rectangle (2.4849,0.5); \node[text=white] at (1.9356,0.25) {$p=3$: $\log3$};
 \node[anchor=east] at (-0.1,-0.45) {size};
 \fill[rust!30] (0,-0.7) rectangle (2.4849,-0.2); \node at (1.2425,-0.45) {$\log|12|$};
 \node[anchor=west,text=ink!70] at (2.55,-0.1) {equality: $|12|\prod_p|12|_p=1$};
 \begin{scope}[yshift=-1.6cm]
 \node[anchor=east] at (-0.1,0.25) {$T=U$ ($p=3$):\quad savings};
 \fill[tealblue!60] (0,0) rectangle (0.4055,0.5); \node[anchor=west] at (0.42,0.25) {$p=3$: $\log\frac32$ \;(all other primes: $0$)};
 \node[anchor=east] at (-0.1,-0.45) {size};
 \fill[rust!30] (0,-0.7) rectangle (1.4722,-0.2); \node at (0.736,-0.45) {$\log\|U\|_2=\frac12\log19$};
 \node[anchor=west,text=ink!70] at (2.55,-0.1) {strict inequality};
 \end{scope}
 \draw[ink!30] (0,0.7)--(0,-2.45);
\end{tikzpicture}
\caption{The tensor product formula \eqref{eq:pfQ} as a ledger, drawn to scale. The savings $H(T)-B_p(T)$ at all primes are paid for by the archimedean size. For a scalar this is the classical product formula, with equality. For a matrix with separated legs it is an inequality.}\label{fig:ledgerpf}
\end{figure}

\Cref{ex:smith} shows how soft the formula is for a single matrix. Beyond the divisibility of all its entries, a matrix saves at most $\log r$ at each prime. The Vandermonde matrix has a column of ones, so its entries have no common factor and its whole saving at $p$ is at most $\log(M+1)$. The determinant in \eqref{eq:vandermonde}, by contrast, records the full multiplicity $v_p(n)\log p$. A single Vandermonde matrix, placed as a two-leg tensor, therefore yields far less than \eqref{eq:vandermonde}. This is why the proof works with families of tensors, sectors of fixed degree and normalized limits (\cref{subsec:pressure}).

\subsection{The residue-field functional}\label{subsec:J}
The proof needs a functional over the residue field $\F_q$ at a fixed auxiliary prime. The heuristic is this. At a very small scale the soft maximum becomes a hard maximum. Terms divisible by the prime then contribute negatively and become invisible, so what survives to first order is the reduction modulo the prime. Accordingly $J$ is obtained from one functional $\mathcal P$ at a place over $q$ by \emph{collapsing the placement}.

\begin{proposition}[{\cite[Lemma~4.3]{OAI-ERH}}]\label{prop:J}
For each functional $\mathcal P$ at a place $v$ as in \cref{thm:pf} there is a geometric tensor functional $J$ over the residue field such that
\[
 J(\overline T)\le\mathcal P(T)\le H(T)\qquad(T\ \text{integral at }v).
\]
Explicitly, $J(\overline T)=\lim_{a\downarrow0}\mathcal P_a(T)/a$, where $T$ is any integral lift and $\mathcal P_a$ is $\mathcal P$ evaluated after dilating all positions by $a$.
\end{proposition}

At $a=0$ we have $\mathcal P_0(T)=\lambda\log\|T\|_v$, which is $0$ for an integral $T$ with a unit entry. The limit does not depend on the lift. Two lifts differ by a tensor $T-T'$ with $\lambda\log\|T-T'\|_v<0$, and the soft-maximum rule makes its contribution $o(a)$ \cite[proof of Lemma~4.3]{OAI-ERH}. For example, take $T=\operatorname{diag}(1,p)$ at a place over $p$ with legs at distance $1$. Its reduction is $\operatorname{diag}(1,0)$, of rank one, so $J(\overline T)=0$, whereas $H(T)=\log2$. The second summand, divisible by the prime, has disappeared. In \cref{sec:architecture}, $J$ is always built from a functional at the auxiliary prime $q$, never at a counted prime $p$. We found no analogue of this construction in \cite{OAI-ATG,OAI-ADL}, where the ratio $H(T;tx)/t$ appears only in the opposite limit $t\to\infty$, to homogenize; we did not search earlier papers of the series.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \foreach \s/\x/\lab in {1/0/{a=1},0.55/3.6/{a=\tfrac12},0.18/6.6/{a\to0}}{
  \begin{scope}[xshift=\x cm]
   \coordinate (o) at (0,0);
   \coordinate (p1) at (1.6*\s,0.2*\s);
   \coordinate (p2) at (0.5*\s,1.4*\s);
   \coordinate (p3) at (-0.9*\s,0.6*\s);
   \fill[tealblue!12] (p1)--(p2)--(p3)--(o)--cycle;
   \draw[tealblue] (p1)--(p2)--(p3)--(o)--cycle;
   \foreach \p in {o,p1,p2,p3} \fill[tealblue] (\p) circle(1.5pt);
   \node at (0.3,-0.55) {$\lab$};
  \end{scope}}
 \draw[-{Stealth[length=2mm]},ink!60] (2.2,0.6)--(2.9,0.6);
 \draw[-{Stealth[length=2mm]},ink!60] (5.2,0.6)--(5.9,0.6);
 \node[align=left,anchor=west] at (7.6,0.55) {$\displaystyle J(\overline T)=\lim_{a\downarrow0}\frac{\mathcal P_a(T)}{a}$\\[4pt] multiples of $q$ become invisible;\\ only $T\bmod q$ survives};
\end{tikzpicture}
\caption{The residue-field functional (\cref{prop:J}). Shrink all positions by a factor $a$ and evaluate a functional $\mathcal P$ at a place above $q$. The first-order term as $a\to0$ is a geometric functional over $\F_q$, bounded by $H$.}\label{fig:collapse}
\end{figure}

\subsection{From single tensors to families: reads and pressure}\label{subsec:pressure}
In the upper bound, functionals are never evaluated on one tensor in isolation; the proof uses two devices.

\emph{Holding and reads.} A value is \emph{held} on a polytope if it can be decoded at each of its vertices, i.e.\ if it is a function of the labels of the legs at each vertex \cite[\S\S4.1, 6]{OAI-ERH}. A value $x$ in a finite abelian group $G$ may also be made available through shares $u_1,\dots,u_k$ with $\sum u_i=x$, the share $u_i$ being held on a polytope $K_i$ containing the origin. This is a \emph{read} with profile $f=\min_ih_{K_i}$. Its cost is measured relative to its \emph{baseline}, the value for $x=0$, which is
\[
 B=(\log|G|)\int\Bigl(\sum_ih_{K_i}-f\Bigr)\,d\mu .
\]
The increase of the functional beyond this baseline depends only on the profile $f$, is nondecreasing in $f$, and is jointly convex in the scale factors of several reads \cite[Thm.~6.3]{OAI-ERH}.

\Cref{ex:holding} is the simplest read (\cref{fig:read}). With $G=\Z/2$, the shares $w$ and $z$ are held on the segments $K_1$ from $O$ to $(1,0)$ and $K_2$ from $O$ to $(0,1)$, and $x=y$. The baseline $z=w$ is the shared label on $K_1\cup K_2$, of value $W(K_1\cup K_2)\log|G|$. For a fresh label the increase over the baseline is
\[
 \bigl(W(K_1)+W(K_2)-W(K_1\cup K_2)\bigr)\log|G|=(\log|G|)\int\min(h_{K_1},h_{K_2})\,d\mu=\Bigl(1-\frac1{\sqrt2}\Bigr)\log|G| ,
\]
the number found in \cref{ex:holding}. For segments in opposite directions it would vanish even for a fresh label \cite[\S6]{OAI-ERH}. This fresh-label increment is the kind of information that the gain in \cref{subsec:gainidea} must preserve. Reads turn questions about information into questions about piecewise-linear functions on the circle of directions.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.55cm,y=1.55cm,font=\footnotesize]
 \begin{scope}
  \node[font=\small\bfseries] at (0.45,1.45) {positions};
  \fill[ink!5] (0,0)--(1,0)--(0,1)--cycle;
  \draw[ink!30,dashed] (1,0)--(0,1);
  \draw[tealblue,line width=1.4pt] (0,0)--(1,0);
  \draw[rust,line width=1.4pt] (0,0)--(0,1);
  \fill[ink] (0,0) circle(1.6pt);
  \node[below left] at (0,0) {$O$};
  \node[tealblue,below] at (0.6,-0.02) {$K_1$};
  \node[rust,left] at (-0.02,0.6) {$K_2$};
  \node[align=center] at (0.45,-0.6) {shares $u_1,u_2$ held on $K_1,K_2$,\\ $x=u_1+u_2$};
 \end{scope}
 \begin{scope}[xshift=5.6cm]
  \node[font=\small\bfseries] at (0.45,1.5) {momenta};
  \draw[-{Stealth},ink!50] (-0.3,0)--(1.25,0) node[right]{$s$};
  \draw[-{Stealth},ink!50] (0,-0.3)--(0,1.2) node[left]{$r$};
  \begin{scope}\clip (0,0) rectangle (1.1,1.1);
   \draw[tealblue!45,dashed] (0.5,0) circle(0.5); \draw[rust!45,dashed] (0,0.5) circle(0.5);
  \end{scope}
  \begin{scope}\clip (0.5,0) circle(0.5); \filldraw[fill=tealblue!22,draw=tealblue,thick] (0,0.5) circle(0.5); \end{scope}
  \begin{scope}\clip (0,0.5) circle(0.5); \draw[tealblue,thick] (0.5,0) circle(0.5); \end{scope}
  \node[tealblue!80,right] at (0.95,0.32) {$h_{K_1}$};
  \node[rust!80,above] at (0.32,0.98) {$h_{K_2}$};
  \node[align=center] at (0.45,-0.6) {polar graph of $f=\min(h_{K_1},h_{K_2})$:\\ a lens, positive exactly on the open quadrant};
 \end{scope}
\end{tikzpicture}
\caption{The read of \cref{ex:holding}: two shares held on the unit segments $K_1$, $K_2$. For a fresh label, the information beyond the baseline is $(\log|G|)\int f\,d\mu$, the integral of the profile over the circle of directions. On the right, the polar graphs of $h_{K_1}$ and $h_{K_2}$ (dashed) lie on the circles with diameters $K_1$ and $K_2$, and that of $f$ is the shaded lens where the two discs meet; here $\int f\,d\mu=1-1/\sqrt2$.}\label{fig:read}
\end{figure}

\emph{Pressure.} A read measures one value. The upper bound must measure how much of the degree of a polynomial is carried by the powers of an output (the model computation in \cref{subsec:upper} fixes one power $z^k$). For this a tensor is given a \emph{degree leg}, with one index for each power, and a score per unit of degree \cite[\S7.1]{OAI-ERH}. The simplest model shows why three further choices are forced. Take the wire $T=\sum_{d\ge0}e_d\otimes e_d$ with legs at distance $\ell$, where $d$ is a degree, and the score $-a$ per unit of degree, $a>0$. This array has infinitely many entries, so no functional is ever applied to it directly: only its sectors, defined next, are evaluated, and each sector is a finite tensor \cite[\S7.1]{OAI-ERH}.

\emph{Why families.} One copy sees nothing: each degree alone is a $1\times1$ block, of value $0$ and score $-ad$, and the best choice is $d=0$. In $N$ copies the entries of total degree $D$ form a wire of size $\binom{N+D-1}{D}$, the number of ways to distribute $D$ among the copies. The information lies in this distribution. \emph{Why sectors.} These blocks are the \emph{sectors} $T_{N,D}$. The score is constant on a sector and can be added to its value; on the direct sum of all degrees (H5) would mix them. \emph{Why normalized limits.} The \emph{rate} of a sector is $(H(T_{N,D})-aD)/N$, and the \emph{pressure} $R$ is the supremum over sequences with $D=O(N)$ of the upper limits of the rates \cite[\S7.1]{OAI-ERH}. Only $O(N)$ sectors have $D=O(N)$, so replacing their sum by the largest term costs $O(\log N)$ by (H5), which disappears after division by $N$; in the limit pressure is additive under tensor products of arrays with separate legs and without markers \cite[\S7.1]{OAI-ERH} and jointly convex in placements and scores. For the wire, Stirling's formula with $\delta=D/N$ gives \cite[\S7.4]{OAI-ERH}
\[
 R(a)=\sup_{\delta\ge0}\Bigl(\ell\bigl[(1+\delta)\log(1+\delta)-\delta\log\delta\bigr]-a\delta\Bigr)=\ell\log\frac1{1-e^{-a/\ell}},\quad\text{attained at }\ \delta^*=\frac1{e^{a/\ell}-1}.
\]
For $\ell=1$ and $a=\log2$ the optimal sectors carry one unit of degree per copy and $R=\log2\approx0.693$, while the best rates for $N=10$ and $N=100$ are only about $0.455$ and $0.658$.

\emph{Why the slope.} Each rate is affine in the score with slope $-D/N$, so $R$ is convex and its slope records the degree per copy of nearly optimal sectors; in the model $R'(a)=-\delta^*(a)$. The slope thus measures how the optimum allocates degree to the scored variable. As an analogy only: $R/\ell=\log\sum_de^{-ad/\ell}$ is the log-partition function of one bosonic mode with energy $a$ at temperature $\ell$, $R$ is the Legendre transform of the entropy term, and $\delta^*$ is the Bose--Einstein occupation number. For this model the identities are exact, and the paper speaks of ``Bose pressure''; in general pressure is defined by the limit above. \emph{The link to activation.} A tag at $p$ lowers the score by $d_p\log p$ per power (\cref{subsec:tags}). By convexity, lowering the score by $\beta$ raises the pressure by at least $\beta$ times the degree per copy, as $R(a-\beta)\ge R(a)+\beta\delta^*(a)$ in the model. Summed over the primes, these gains are bounded, through the product formula applied to one nearly optimal sector, by the archimedean size and an entropy term. This is the activation inequality of \cref{subsec:upper}, which bounds the degree per copy $\bar k$ carried by an output, the slope just described.

\subsection{What is classical, what is new, and what the proof needs}\label{subsec:novelty}
The following assessment is ours, based on the papers' own accounts; we have not reviewed the literature systematically and make no priority claims. \Cref{fig:layers} shows the layers. \emph{Classical} are Strassen's restriction and degeneration preorders and his asymptotic spectrum with its duality theory \cite{Strassen1987,Strassen1988}, explicit spectral points \cite{Strassen1991,CVZ2023} (see the survey \cite{WZ2026}), and the mean width of finite point sets in the theory of diversities \cite{BryantTupper2014}, whose connection \cite{OAI-ATG,OAI-ADL,OAI-ERH} credit Bryant and Tupper with pointing out. \emph{Presented as new} in \cite{OAI-EUC} are legs placed in a metric space with compatible spectral points on all finite sets of positions, their existence over every field with wires costing Euclidean distance, the forced mean-width value \eqref{eq:sharedlabel} and the CAT(0) geometry of spectral spaces (a contemporaneous paper builds on part of this \cite{Zhou2026}); in \cite{OAI-ATG,OAI-ADL}, spectral points compatible with $2$-adic and archimedean errors, local functionals at all places and the tensor product inequality; and in \cite{OAI-ERH}, the uniform version over $\overline\Q$ (\cref{thm:pf}), $J$, reads, pressure, tags and the construction of \cref{sec:architecture}. In our view the framework is a synthesis of Strassen's spectrum, convex geometry and heights, joined by the placement of legs.

\emph{What a reader of the proof needs.} To follow the natural-language proof one needs the axioms (H1)--(H5) with the mean-width calculus \eqref{eq:sharedlabel}, \eqref{eq:reveal}, the local functionals with \cref{thm:pf} as a black box, the functional $J$, reads and pressure. Strassen's duality theorem, the construction of spectral points, the CAT(0) geometry, the modular spectral flats and the proof of \cite[Thm.~A.1]{OAI-ADL}, with its archimedean functionals and Hodge-theoretic part, can be postponed. Arithmetic tensor geometry does not by itself prove ERH; the mathematics that does is the top layer of \cref{fig:layers}, built in \cite{OAI-ERH}. The uniformity in the number field likewise has two sources: the tensor product formula holds over all number fields at once, while the divisibility comes from Frobenius congruences and Dwork's splitting function, which are independent of tensors. The Lean development needs less and proves part of it differently: its reachable part is a planar, finite-place slice, with the product formula proved at the finite places, tensor by tensor, by a different route and without the archimedean local functionals of \cite{OAI-ADL} (\cref{sec:formalization}). The two scopes should not be conflated.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
 lay/.style={rectangle,rounded corners=2pt,draw=ink!50,minimum width=14.4cm,minimum height=.56cm,anchor=west}]
 \node[lay,fill=ink!4] at (0,0.0) {};
 \node[anchor=west] at (0.1,0.0) {Strassen: restriction, asymptotic spectrum, duality};
 \node[anchor=east] at (14.3,0.0) {\cite{Strassen1987,Strassen1988}};
 \node[lay,fill=ink!4] at (0,0.66) {};
 \node[anchor=west] at (0.1,0.66) {explicit spectral points: support functionals (oblique, any field), quantum functionals ($\C$)};
 \node[anchor=east] at (14.3,0.66) {\cite{Strassen1991,CVZ2023}};
 \node[lay,fill=tealblue!8] at (0,1.32) {};
 \node[anchor=west] at (0.1,1.32) {Euclidean tensor geometry: legs at points, temperature $W(S)$, CAT(0) spectral spaces};
 \node[anchor=east] at (14.3,1.32) {\cite{OAI-EUC}};
 \node[lay,fill=tealblue!14] at (0,1.98) {};
 \node[anchor=west] at (0.1,1.98) {arithmetic tensor geometry: modular spectral flats, local functionals at all places};
 \node[anchor=east] at (14.3,1.98) {\cite{OAI-ATG,OAI-ADL}};
 \node[lay,fill=tealblue!22] at (0,2.64) {};
 \node[anchor=west] at (0.1,2.64) {adelic comparison: tensor product formula; uniform $H$ over $\overline\Q$; residue functional $J$};
 \node[anchor=east] at (14.3,2.64) {\cite{OAI-ADL,OAI-ERH}};
 \node[lay,fill=rust!12] at (0,3.3) {};
 \node[anchor=west] at (0.1,3.3) {ERH-specific: tags (Dwork), activation, digits, slope filters, reflection, angular clock};
 \node[anchor=east] at (14.3,3.3) {\cite{OAI-ERH}};
\end{tikzpicture}
\caption{The layers behind the proof, from classical (bottom) to ERH-specific (top).}\label{fig:layers}
\end{figure}

\begin{remark}[Provenance of $H$]\label{rem:provenance}
The proof of \cref{thm:pf} in \cite{OAI-ERH} starts from \cite[Thm.~A.1]{OAI-ADL}, which gives, for a fixed totally imaginary field, a geometric functional with a probability distribution of local functionals at every place satisfying an averaged form of \eqref{eq:pf}. By restriction and compactness \cite{OAI-ERH} passes to a single $H$ over $\overline\Q$ serving all fields and all $\lambda$, as needed because its local arguments adjoin different roots at different primes. The functional of \cite{OAI-ADL} is built from the modular spectral flats of \cite[Thm.~5.8]{OAI-ATG}.
\end{remark}

\subsection{Concepts and their roles}\label{subsec:roles}
\Cref{tab:roles} is a guide rather than a dictionary (notation is in \cref{app:glossary}). In our reading two features hold its entries together: the functionals are invariant under changes of basis made separately at each point (integral ones for $\mathcal P$), as in the Vandermonde argument, and all of them are evaluated on one tensor, so that Frobenius at $p$ and Frobenius at $q$ act on the same object.

\begin{table}[!ht]
\caption{The main concepts of arithmetic tensor geometry and their roles in the proof of ERH.}\label{tab:roles}
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.17\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.2\linewidth}@{}}
\toprule
concept & why it is introduced & key property & role in the proof\\
\midrule
placed tensor & $(w,z)$ as one label fixes $w+z$ & one local map per point & $T\subset T^+$ (\S\ref{subsec:objects})\\
asymptotic spectrum & why log-sum-exp & detects asymptotic restriction & background (\S\ref{subsec:temperature})\\
mean width $W$ & temperature of a shared label & forced value; copy cost \eqref{eq:reveal} & $\Blow$, budgets (\S\S\ref{subsec:eT}, \ref{subsec:tools})\\
$H$ & information as one number & soft log-rank & both bounds (\S\ref{subsec:eT})\\
$\mathcal P$ at $p$ & divisibility hidden in units & sees all elementary divisors & tags (\S\ref{subsec:tags})\\
product formula & local savings vs.\ global size & \eqref{eq:pf}; equality for scalars & activation (\S\ref{subsec:upper})\\
$J$ over $\F_q$ & nondegeneracy at $q$ & $J(\overline T)\le\mathcal P(T)\le H(T)$ & the excess $e(T)$ (\S\ref{subsec:eT})\\
reads & information split into shares & depends only on the profile & the gain (\S\ref{subsec:gainidea})\\
pressure & allocation of degree to powers & convex; slope $=$ degree per copy & activation (\S\ref{subsec:upper})\\
\bottomrule
\end{tabularx}
\end{table}
\section{The architecture of the OpenAI proof}\label{sec:architecture}

We describe the proof for $K=\Q$, as \cite[\S\S1.2, 2]{OAI-ERH} does. \Cref{sec:numberfields} explains what changes for general $K$. The proof has two halves, which bound the same quantity from opposite sides (\cref{fig:architecture}). The first half (\cref{subsec:parameters,subsec:excess,subsec:objects,subsec:eT,subsec:accounting,subsec:tags,subsec:upper}) is \emph{the accounting}. It shows that if RH fails, the quantity is small. The second half (\cref{subsec:lower,subsec:gainidea,subsec:tools}) is \emph{the construction}. It shows unconditionally that the quantity can be large.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
 box/.style={rectangle,rounded corners=2pt,draw=ink!50,fill=ink!3,align=center,text width=4.3cm,minimum height=.9cm},
 hbox/.style={box,draw=tealblue,fill=tealblue!6},
 gbox/.style={box,draw=rust,fill=rust!6},
 e/.style={-{Stealth[length=2mm]},draw=ink!80}]
\node[box] (zero) at (0,0) {zero of $\zeta$ off the line};
\node[box] (excess) at (0,-1.45) {persistent prime excess\\ $S(X,s;E)\ge\log q+m^{-1+\xi}$};
\node[box] (atg) at (5.6,0) {$H$, product formula,\\ residue functional $J$};
\node[box] (tags) at (5.6,-1.45) {tags (Dwork, $d_p$), transfer,\\ activation inequality};
\node[hbox] (upper) at (2.8,-3.1) {\emph{upper bound} (\cref{thm:upper}):\\ $e(T)\le o(1)$ for all admissible $T$};
\node[box] (geom) at (11,-1.45) {width calculus, reflection,\\ slope filters, angular clock};
\node[gbox] (lower) at (11,-3.1) {\emph{lower bound} (\cref{thm:lower}):\\ $e(T)\ge c_0A-o(A)$ for one $T$};
\node[box] (contr) at (6.9,-4.65) {contradiction: same $H,J$, $A\to\infty$};
\draw[e] (zero)--(excess);
\draw[e] (excess)--(upper);
\draw[e] (atg)--(tags);
\draw[e] (tags)--(upper);
\draw[e] (atg.east)-|(geom.north);
\draw[e] (geom)--(lower);
\draw[e] (upper.south)|-(contr.west);
\draw[e] (lower.south)|-(contr.east);
\end{tikzpicture}
\caption{The two bounds for the excess per output (after \cite[Fig.~2.2]{OAI-ERH}). Only the left branch uses the zero. The right branch is an unconditional construction.}\label{fig:architecture}
\end{figure}

\subsection{The parameters}\label{subsec:parameters}
Primes are counted near a large scale $X\to\infty$. Fix a large auxiliary prime $q$ and put
\[
 m=q^u\asymp X^{1/2-\delta},\qquad \xi=\delta/1000,\qquad A=\bigl\lfloor\sqrt{\log m}\bigr\rfloor .
\]
Here $u$ is an integer and $\delta>0$ is fixed by the zero: if the zero has real part $\beta_*>\frac12$, one takes $10\delta<\beta_*-\frac12$ \cite[\S3]{OAI-ERH}. The \emph{multiplicity} $m$ is a power of $q$, so that $b^m\equiv b\pmod q$ for every integer $b$. The integers whose information we measure lie in $[0,q^{m+A})$: they have $m$ ordinary base-$q$ digits and $A$ extra digits, and their logarithmic size is at most $(m+A)\log q$. Two requirements fix the order of $A$. First, $A\log q=o(\log m)$, so that the extra digits are almost free in size. Second, $A/(\log\log m)^{C_0}\to\infty$, so that the gain beats the carry losses of the assembly \cite[\S14]{OAI-ERH}. The choice $A=\lfloor\sqrt{\log m}\rfloor$ satisfies both. Finally, $c_0=\frac{\Delta\log q}{100}$, where $\Delta>0$ is the explicit constant of \cref{thm:lower}.

\subsection{From a zero to a persistent excess of primes}\label{subsec:excess}
For a finite union of intervals $E\subset\R_{>0}$ of logarithmic length $\int_Edt/t=\log q$ and a dilation factor $s>0$, put
\[
 S(X,s;E)=\sum_{sp/X\in E}d_p\log p,\qquad d_p=\frac{p-1}{p^2}=\frac1p-\frac1{p^2}.
\]
By the prime number theorem $S(X,s;(1,q])=\log q+o(1)$: the main term is the logarithmic length of the window, chosen to be exactly the size of one base-$q$ digit.

If RH fails, the functional equation provides a zero $\rho_*$ with $\frac12<\Re\rho_*<1$. The explicit formula (\cref{subsec:explicit}), smoothed on the logarithmic scale by a Gaussian of variance proportional to $\log X$, isolates the contribution of one dominant zero or conjugate pair. One keeps the dilations where this contribution is positive and chooses at random, for each short piece of $[0,\log q)$, one translate by a multiple of $\log q$; exponentiating gives a set $E$ of logarithmic length $\log q$ whose prime sum approximates the smoothed one. Lemma~3.3 of \cite{OAI-ERH} supplies such a set $E$ (with regular data), with
\begin{equation}\label{eq:excess}
 S(X,s;E)\ \ge\ \log q+m^{-1+\xi}\qquad\text{for all $s$ in a set $\mathcal I$ of dilations}.
\end{equation}
Theorem~3.1 of \cite{OAI-ERH} packages the corresponding criterion, for one interval of dilations and $m\asymp X^{1/2-\delta}$, as an equivalence. Under RH the left side exceeds the main term by only $O(X^{-1/2}m^\xi)\log q$, which is $o(m^{-1+\xi})$. Multiplying \eqref{eq:excess} by $m$ gives
\begin{equation}\label{eq:mexcess}
 m\,S(X,s;E)\ \ge\ m\log q+m^{\xi}.
\end{equation}

\subsection{Momenta, holding, and the tensors $T\subset T^+$}\label{subsec:objects}
The auxiliary object is a \emph{centered label tensor} $T$ with entries $0$ and $1$ \cite[\S4.1]{OAI-ERH}. Its first leg, the full row label $i$, sits at the origin $O$. Its other legs record functions of $i$, called \emph{signals}, at various points of the plane. A signal is \emph{held} on a polytope if it is determined by the labels at each vertex.

Besides positions $x\in\R^2$ the proof uses \emph{momenta} $P=(s,r)$, points of the dual plane. They pair with positions through $x\cdot P$, and $s(P)=s$ is the horizontal coordinate. A momentum is a direction together with a scale. Support functions $h_K(P)=\max_{x\in K}x\cdot P$ measure how far a polytope reaches in a given momentum, and copying costs are integrals over momenta, as in \eqref{eq:reveal}. Each low signal (defined below) carries a \emph{frequency band}, a finite union of intervals of positive reals that meets every orbit of multiplication by powers of $q$; the signal can supply tags only at momenta $P$ for which $s(P)$, rescaled by the dilation scale of the primes tested, lies in its band \cite[\S5.2]{OAI-ERH}. Through these bands, $s(P)$ is matched against that scale.

Two kinds of copies are added to $T$ to form $T^+$, all on the horizontal axis through $D=(1,0)$. For each \emph{low signal} $x_i$, held on a polytope $K_i\ni O$, only the \emph{residue} $x_i\bmod q$ is copied, to a point $V_i=v_iD$; these residues will supply tags (\cref{subsec:tags}). For each of $n$ \emph{outputs} $y$ (also called \emph{lanes}), the \emph{exact} value is copied to the point $D/100$.

\subsection{The excess per output and what it means}\label{subsec:eT}
The low residue copies are paid for by an explicit allowance, the cost of copying an \emph{independent} $q$-valued label from $K_i$ to $V_i$, as in \eqref{eq:reveal}:
\[
 \Blow=(\log q)\sum_i\int\bigl(V_i\cdot P-h_{K_i}(P)\bigr)_+\,d\mu(P)=(\log q)\sum_i\bigl(W(K_i\cup\{V_i\})-W(K_i)\bigr).
\]
The quantity of interest is the \emph{excess per output} \cite[(5.1)]{OAI-ERH}:
\begin{equation}\label{eq:eT}
 e(T)=\frac{J(\overline{T^+})-H(T)-\Blow}{n}.
\end{equation}
In words, $ne(T)$ is the information modulo $q$ in the exact outputs, beyond what the tensor already carried and what the residue copies were paid for. It is the tensor analogue of the factor $q$ in the last column of \cref{ex:labelrank}. There, appending $y$ multiplied the rank by $q$ exactly because the residue $c$ did not determine $y$.

A family of such tensors, indexed by $X$, is \emph{admissible} \cite[Def.~5.3]{OAI-ERH} if (i) its outputs satisfy the size bound $\log|y|\le m\log q+o(\log m)$; (ii) its low signals satisfy bounds on their number and sizes, together with an \emph{angular budget} (\cref{subsec:sqrt}); and (iii) it passes the \emph{tag test} of \cref{subsec:tags}.

\subsection{The accounting in one paragraph}\label{subsec:accounting}
In our words, the idea is as follows. \emph{Tags and digits break even:} the main term of the prime sum is $\log q$, the size of one base-$q$ digit, so an output with $m$ ordinary digits has size $m\log q$ and its $m$ tags save $m\log q$ at the primes. \emph{The zero creates a surplus:} if RH fails, the savings exceed this by $m^\xi$, by \eqref{eq:mexcess}, far more than the cost $A\log q=o(\log m)$ of the extra digits; so the arithmetic side cannot afford to let the extra digits carry unpaid information modulo $q$, and the product formula turns this into $e(T)\le o(1)$. \emph{The construction makes them carry information anyway:} without using the zero, it makes the extra digits carry at least $c_0$ of fresh information per digit while the outputs still pass the tag test, so that $e(T)\ge c_0A-o(A)$. \Cref{fig:ledger} shows the ledger. In this sense the gain is \emph{the information in the extra digits that the arithmetic cannot afford to see}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
 \node[anchor=east] at (-0.2,0.35) {savings at primes};
 \fill[tealblue!25] (0,0) rectangle (7,0.7); \node at (3.5,0.35) {$m\log q$ (main term, one $\log q$ per tag)};
 \fill[tealblue!60] (7,0) rectangle (9.2,0.7); \node[text=white] at (8.1,0.35) {$+\,m^\xi$};
 \node[anchor=east] at (-0.2,-0.65) {archimedean size};
 \fill[rust!20] (0,-1) rectangle (7,-0.3); \node at (3.5,-0.65) {$m\log q$ ($m$ ordinary digits)};
 \fill[rust!50] (7,-1) rectangle (8.2,-0.3); \node[below] at (7.6,-1) {$A\log q$};
 \fill[rust!35] (8.2,-1) rectangle (8.8,-0.3); \node[below] at (8.5,-1) {$\mathcal E$};
 \draw[ink!40,dashed] (7,0.9)--(7,-1.2);
\end{tikzpicture}
\caption{The ledger of the upper bound, per output (bar lengths schematic). The excess $m^\xi$ beats the extra digits $A\log q$ and the entropy term $\mathcal E$ (\cref{subsec:upper}).}\label{fig:ledger}
\end{figure}

\subsection{Tags: multiplicity at the primes $p$}\label{subsec:tags}
In the Vandermonde argument, divisibility at $p$ came from replacing $Y^{kp}$ by $(Y^p-Y)^k$ after a $p$-dependent change of basis. The OpenAI proof compares outputs through translation matrices $z\mapsto z+c$ (\cref{subsec:upper}), so it needs a version compatible with translations, and uses exponential generating series corrected by the congruence $z^p\equiv z\pmod p$. Following Dwork \cite{Dwork1962}, the correction factor is the splitting function $\exp(\pi(Z-Z^p))$ with $\pi^{p-1}=-p$. Via the Artin--Hasse exponential $E_p$,
\[
 \exp(\pi Z-\pi Z^p)=E_p(\pi Z)\prod_{j\ge2}\exp\Bigl(-\frac{(\pi Z)^{p^j}}{p^j}\Bigr),
\]
and the coefficient of degree $k$ has $p$-adic valuation at least $k\,d_p$ with $d_p=(p-1)/p^2$ \cite[\S9]{OAI-ERH}. The binding factor is $j=2$, whose coefficients attain this slope only asymptotically (we rederived this). Relative to the Vandermonde weight $1/p$, the price of using exponentials is $1/p^2$.

One \emph{tag} at $p$ certifies the following. On the part of the tensor carrying a power $z^k$, the local functional may lower its score by $k\,d_p\log p$ and still be bounded above \cite[Thm.~9.2]{OAI-ERH}. This is the analogue of $\mathcal P\le H-k\,d_p\log p$ in \cref{ex:padic}: the values themselves may be units.

\emph{Products.} A signal that is a product of $m$ factors should receive $m$ tags, one from each factor. The paper tracks tags with momenta \cite[Def.~5.1]{OAI-ERH}. If $xy$ is tested at momentum $P$, every splitting $P=P_1+P_2$ must be checked, and the tag counts at $P_1$ and $P_2$ add. The model is the valuation of a convolution, $\nu([X^d]uv)\ge\min_{i+j=d}(\nu(u_i)+\nu(v_j))$. This is schematic: counts are truncated at $m$, and the paper works on a compactified momentum plane.

\begin{example}[Why every splitting matters]\label{ex:slope}
Let $g(X)=1+pX+X^2$. In $[X^2]g(X)^2=1+p^2+1$ only the middle term, from the splitting $2=1+1$, is divisible by $p^2$. Replacing $X$ by $XY$ in the first factor separates the splittings: $[X^2]g(XY)g(X)=1+p^2Y+Y^2$ and $[X^2Y]g(XY)g(X)=p^2$. A monomial $X^jY^j\cdot X^k$ has slope $j/(j+k)$, and slope $\frac12$ forces $j=k$ \cite[\S2.7]{OAI-ERH}. The construction uses the same device with momenta in place of degrees (\cref{subsec:tools}). It keeps only terms whose slopes force each of the $m$ factors to carry about $1/m$ of the horizontal momentum, so that each factor supplies one tag.
\end{example}

\emph{The tag test} \cite[Def.~5.3]{OAI-ERH} fixes two initial conditions. A value held on a polytope $U$ supplies all $m$ tags at every momentum $P$ with $h_U(P)>\frac34$ (a fixed threshold). Each low signal supplies one tag where $s(P)$, suitably scaled, lies in the interior of its frequency band and $V_i\cdot P>\frac34$. The test then requires every output to pass $m$ tags at every momentum with $s(P)=1$, in every bookkeeping system obeying the product rule (a ``virtual spectral algebra''). The test is purely combinatorial. A transfer theorem, proved by an ultraproduct of counterexamples, turns it into simultaneous certificates for the local estimates at all relevant primes \cite[Thm.~10.1]{OAI-ERH}. The construction can therefore check the test without ever evaluating a functional at $p$.

\subsection{The upper bound}\label{subsec:upper}
The upper bound is proved through the pressure of \cref{subsec:pressure}, not through single tensors: tags bound local pressures, and the product formula, applied to nearly optimal sectors, limits the degree that an output can carry.

\begin{theorem}[{Arithmetic bound \cite[Thm.~5.5]{OAI-ERH}}]\label{thm:upper}
Let the data be regular in the sense of \cite[Def.~3.2]{OAI-ERH} (the digit prime and the parameters of \cref{subsec:parameters}, together with bands satisfying mild regularity conditions), and assume the prime excess inequality \eqref{eq:excess}. For $H$ as in \cref{thm:pf} and $J$ the residue functional at a prime above $q$, every admissible family satisfies $J(\overline{T^+})\le H(T)+\Blow+o(n)$, i.e.\ $e(T)\le o(1)$.
\end{theorem}

\emph{A model computation} \cite[\S2.6]{OAI-ERH}. The paper first explains the bound on a single exponent; the proof itself does not argue entry by entry. Polynomial interpolation turns exact labels into powers: the matrix of translation by an output $z$ on polynomials has entries $\binom{\ell}{k}z^k$ ($0\le k\le\ell$). Fix a power $z^k$ and \emph{pretend} that the product formula could be applied to it alone. Each tag lowers the local score by $k\,d_p\log p$, so $m$ tags at every prime of the window $(X/s)E$ save $k\,m\,S(X,s;E)$ in total. The archimedean size is at most $k(m\log q+o(\log m))$, and by \eqref{eq:mexcess} the saving exceeds it by at least $k\varrho$, with $\varrho=m^\xi/2$. Since the total saving cannot exceed the total size, only the binomial coefficient can absorb the difference:
\[
 k\varrho\le\log\binom{\ell}{k}\le k\log\frac{e\ell}{k},\qquad\text{i.e.}\qquad \frac{k}{\ell}\le e^{1-\varrho}.
\]
In this model only an exponentially small fraction of the degree can be carried by $z$. In Stepanov's language: there cannot be more zeros than poles.

\emph{What the proof actually does.} The proof never applies the product formula to a single entry. That would just be the classical product formula for one number, and the tags would have nothing to act on, since the values may be units. Instead, the chain runs as follows.
\begin{enumerate}
\item \emph{Local estimates.} A tag at $p$ is a certificate that lowering the intercepts of a group of terms by $c\,d_p\log p$ per power still bounds the \emph{local pressure} at a place over $p$ \cite[Thm.~9.2]{OAI-ERH}.
\item \emph{Normalized limits.} One optimizes over groups of terms (\emph{sectors}) of tensor powers, normalizes by the number of copies, and passes to a limit. The relevant quantity is then the exponent per copy $\bar k$ carried by an output in nearly optimal sectors.
\item \emph{Activation.} The local comparisons are summed over the primes. In each use of the inequality, the tensor product formula \eqref{eq:pf} is applied \emph{once}, to a single nearly optimal sector of a tensor power in characteristic~$0$, at all places simultaneously. The result is the \emph{activation inequality} \cite[Thm.~11.2]{OAI-ERH}, which for a single new sensor and no previous ones reads schematically
\[
 \text{gain}\times\bar k\ \le\ \bar k\,h_z+\bar k\log\frac{e\overline{D_f}}{\bar k},
\]
where $h_z$ is the size of the output. The last term plays the role of the binomial allowance in the model. Its corollary \cite[Cor.~11.3]{OAI-ERH} turns a surplus $\varrho$ into the bound $\frac\varrho2\bar k\le U+e^{-\varrho/2}\overline{D_f}$ where $U$ bounds the contribution of previously installed sensors, and hence into a bound on the increase of pressure. Theorem~11.2, through Cor.~11.3, which \S12 invokes at several stages, is the only place where the \emph{tensor} product-formula inequality is used. The construction of $J$ uses only the existence of the local functionals, and Lemma~11.1 uses the classical product formula for one nonzero entry.
\item \emph{From pressure to $e(T)$} \cite[\S12]{OAI-ERH}, in outline. ``Sensors'' are installed at the scales where the prime excess is available, with surplus $\varrho=m^\xi/2$; here the angular budget, of size about $m^2$, must be $o(X)$ (\cref{subsec:sqrt}). Frobenius propagates surpluses to all smaller scales. Finally the exact outputs are \emph{extracted}: in characteristic $0$, an interpolation shared by many copies recovers the output labels from their powers at a cost $O(m^{-2})$ per output. Only then are coefficients reduced modulo $q$, using $J\le H$; reversing this order would identify outputs such as $0$ and $q$. This is the long technical part of the paper.
\end{enumerate}

\needspace{8\baselineskip}
\subsection{The lower bound}\label{subsec:lower}
The second half of the proof is an unconditional construction.
\begin{theorem}[{Geometric construction \cite[Thm.~5.6]{OAI-ERH}}]\label{thm:lower}
For regular data with $q$ large and any $H,J$ as above there is an admissible family with
\[
 e(T)\ \ge\ \frac{\Delta\log q}{100}\,A-o(A)=c_0A-o(A),\qquad \Delta=\frac12\int_2^3\frac{dt}{(1+t^2)^{3/2}}=\frac12\Bigl(\frac3{\sqrt{10}}-\frac2{\sqrt5}\Bigr)\approx0.0271 .
\]
The construction uses no prime excess and no estimate at the counted primes.
\end{theorem}

\emph{Why multiplicity alone is worthless.} Take $T=D_{\{O,D\}}(q)$, one output with values $0,\dots,q-1$ held at $O$ and at $D$, and no low signals. Since $D\cdot P=1>\frac34$ when $s(P)=1$, the output passes all $m$ tags. But the final copy at $D/100$ lies on the segment $[O,D]$, inside the hull of the points that hold the output. So it is free: $H(T)=J(\overline{T^+})=\log q$ and $e(T)=0$ \cite[\S2.7]{OAI-ERH}. This is the tensor analogue of the zero function in Stepanov's method, which vanishes to every order, and of $n\mapsto n^m$ in \cref{subsec:vandermonde}: in each case the multiplicity is paid for by the very quantity it should beat.

\subsection{Where the gain comes from}\label{subsec:gainidea}
Each output is $y=Y_0+q^mY_1$, where $Y_0$ consists of $m$ ordinary digits and $Y_1$ of the $A$ extra digits. For general $K$, $q^m$ is replaced by a generator $\beta_m$ of $\mathfrak p^m$ (\cref{sec:numberfields}). Let
\[
 \Omega=\{P=(s,r):\ s>0,\ 2\le r/s\le3\}
\]
be a narrow cone of momenta, the \emph{aperture}. The construction holds the independent extra digits on a polytope $K_y$ whose support function vanishes on $\Omega$, for instance (the paper's choice) the thin triangle with vertices $O$, $L(2,-1)$ and $L(-3,1)$ for a large $L$. A final copy at $vD$ sticks out of $K_y$ in every direction of $\Omega$ (\cref{fig:gain}). For an isolated independent $q$-valued label held exactly on $K_y$, the direct-sum law \eqref{eq:sharedlabel} makes the increment of a copy at $vD$ \emph{equal} to the width difference, and
\begin{align*}
 (\log q)\bigl(W(K_y\cup\{vD\})-W(K_y)\bigr)&=(\log q)\int\bigl(v\,s(P)-h_{K_y}(P)\bigr)_+d\mu(P)\\
 &\ge v\log q\int_\Omega s(P)\,d\mu(P)=v\,\Delta\log q
\end{align*}
per digit \cite[\S14]{OAI-ERH}, since $\int_\Omega s\,d\mu=\frac12\int_{\arctan2}^{\arctan3}\cos\theta\,d\theta=\Delta$. With $v=\frac1{100}$ and $A$ digits this is the main term of \cref{thm:lower}. That this gain survives in the full tensor, after the shares, carries and tags are added, is not a consequence of the computation above. It is the content of the assembly estimate and of \cref{thm:lower}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=1.1cm,font=\footnotesize]
 \fill[rust!10] (0,0)--(1.5,-1.15)--(-2.0,-0.3)--cycle;
 \draw[rust,thick] (0,0)--(1.5,-1.15)--(-2.0,-0.3)--cycle;
 \node[rust] at (-0.1,-0.55) {$K_y$};
 \draw[ink!40] (-3.3,0)--(3.2,0);
 \fill[ink] (0,0) circle(1.8pt) node[above left]{$O$};
 \fill[ink] (2.8,0) circle(1.8pt) node[above]{$D$};
 \fill[tealblue] (0.3,0) circle(2pt) node[above right]{$vD$};
 \begin{scope}[shift={(6.3,0)}]
  \draw[ink!40] (0,0) circle(1.2);
  \fill[tealblue!35] (0,0)--(63.43:1.2) arc(63.43:71.57:1.2)--cycle;
  \draw[-{Stealth}] (0,0)--(1.3,0) node[right]{$s$};
  \draw[-{Stealth}] (0,0)--(0,1.4) node[above]{$r$};
  \node[tealblue] at (0.75,1.45) {$\Omega$};
  \node[align=center,anchor=west] at (1.45,-0.6) {momenta $P$:\\ $\Omega$ is $2\le r/s\le3$,\\ $s>0$};
 \end{scope}
\end{tikzpicture}
\caption{The geometry of the gain (schematic; in the proof $vD=D/100$ lies close to $O$). Any polytope $K_y\ni O$ whose support function vanishes on $\Omega$ will do; the paper uses a long thin triangle. On $\Omega$, $vD\cdot P=v\,s(P)>0$, so an independent copy at $vD$ reveals the extra digits.}\label{fig:gain}
\end{figure}

\subsection{The tools of the construction}\label{subsec:tools}
The difficulty is this. Each output $y$ must pass $m$ tags, so its summands must reach far enough in the tested momenta, while its extra digits must stay invisible in the directions of $\Omega$ until the final copy. Moreover, at the primes $p\neq q$ the coefficient $q^m$ is a unit, so the digits cannot be discarded when estimating $y$ at $p$: every summand of $y$ needs multiplicity $m$. The construction writes each output as
\[
 y=w+\sum_{j=m}^{N-1}z_j\qquad(N=m^{1+2\xi}),
\]
and resolves the difficulty with four devices. For each we describe the obstacle, the idea, why it works and what it serves; the details are in \cite[Parts IV--VI]{OAI-ERH}, and the small examples illustrate the mechanism only.

\emph{Shares of $w$ (tags at low cost).} Since $h_{K_y}$ vanishes on $\Omega$, the tags for $y$ in those directions must come from its summands \cite[\S2.7]{OAI-ERH}. Holding all of $w$ at $D$ would supply them, as $D\cdot P=1>\frac34$, but reading $w$ would then be charged at the profile $s_+$ of total mass $1$, and the resulting loss $N(1-\Delta)\log q$ in the assembly estimate \cite[Prop.~14.3]{OAI-ERH} would swamp the gain (our reading of that estimate). The idea is to split $w$ additively into three shares (plus a carry), held on the segments from $O$ to $D$, $2D-a$ and $2D-b$, where $a=L(2,-1)$ and $b=L(-3,1)$ are the far vertices of $K_y$. An additive sharing is read with the \emph{minimum} of the holders' support functions (\cref{subsec:pressure}). That minimum equals $s$ on $\Omega$ and exceeds $\Delta$ in total mass only by $O(1/L)$; in the paper $L=m^{10}$. Yet every share passes all $m$ tags: wherever $K_y$ fails the threshold, i.e.\ $h_{K_y}(P)\le\frac34$ with $s(P)=1$, we have $(2D-a)\cdot P=2-a\cdot P\ge\frac54$, and likewise for $b$. The shares do not hide $Y_1$; that task falls on the $z_j$.

\emph{Slope filters (amplification).} Each $z_j$ must pass $m$ tags by itself. Writing it through an $m$-th power keeps the digit modulo $q$, since $b^m\equiv b$. But the product rule checks every splitting of the momentum, nothing prevents one factor from carrying all of it, and a factor supplies its tag only when its share of the momentum lies in its band near $1/m$. Holding points beyond $\frac34$ would supply all tags at once, but copies there would also reveal the digit (\cref{subsec:lower}). The idea is the device of \cref{ex:slope}, applied to momenta. Each factor is split into \emph{packets} by angular sector, each saturated outside its sector, so that only splittings inside the sectors need checking. For $P=P_x+P_y$ the fraction of horizontal momentum is determined by the slopes $a_w,a_x,a_y$ (the ratios $r/s$) of $P,P_x,P_y$, namely $s(P_x)/s(P)=(a_y-a_w)/(a_y-a_x)$. When the $i$-th factor is multiplied in, one keeps only the output packets whose slope forces this fraction to be within a small tolerance of $1/i$. Inductively each of the $k$ factors then carries about $1/k$ of the momentum at $s(P)=1$, inside its band, and the tags add up to $k$ \cite[Def.~17.2, Thm.~17.1, (18.1)]{OAI-ERH}. In the degree model of \cref{ex:slope}, keeping at step $i$ only the monomials $X^dY^j$ of $g(XY)v_{i-1}(X)$ with $j/d=1/i$ gives $v_3=1+p^3X^3+X^6$, whereas $[X^3]g^3=p^3+6p$ has valuation $1$ for $p\ge5$. In the paper no coefficient is literally divisible by $p$: tags are certificates for pressure comparisons, the filter acts on momenta with a tolerance, and filtering changes the integer signal.

\emph{Reflection by a controlled permutation (nondegeneracy).} For a power of \emph{one} signal two factors have identical slopes, so the fraction above is undefined and no filter can separate them \cite[\S17]{OAI-ERH}. The idea is to make the two factors different signals without losing the information they carry. Start from independent labels $Y$, one for each of the $n$ lanes, and add a uniformly random permutation $\pi$ of the lanes, the \emph{controller}, held only on or below the horizontal axis. Writing $\pi Y=u+d$ (up and down packets), the identity
\[
 uv=\pi\bigl(Y\cdot\pi^{-1}v\bigr)-dv
\]
places the two factors of each product on the right at slopes of opposite sign, where the filter applies. Since $Y$ itself is already available, one must check that the residue of $\pi Y$ still carries fresh information. It does, for a geometric reason \cite[\S16]{OAI-ERH}. The functional $J$ makes the plane a \emph{spectral space}, and every spectral space has a complete geodesic CAT(0) extension preserving all its values \cite[Prop.~3.3, Cor.~3.4, Thm.~4.3]{OAI-EUC}. Take two copies (``pages'') of the plane, glued along the region below the axis where $\pi$ is known, with a twisted functional that applies $\pi$ to the copies on the second page. On each page it agrees with $J$, since there the permutation is a free relabelling of copies \cite[Lemma~16.6]{OAI-ERH}. The wire between the two copies of the point $(0,1)$ is forced to have its largest possible length $2$, the length of the path through $O$ \cite[Lemma~16.7]{OAI-ERH}. The CAT(0) extension then unfolds the two upper half-strips into one flat strip, with the second page reflected below the axis \cite[Lemma~16.8]{OAI-ERH}. So $\pi Y$ seen at a point $V$ behaves like $Y$ seen at the mirror point $V'$ \cite[Cor.~16.9]{OAI-ERH} (\cref{fig:reflection}). With $V=(-1,1)$ and $V'=(-1,-1)$, revealing $\pi Y$ at $V$ gains
\[
 \bigl(W(\{O,V,V'\})-W(\{O,V\})\bigr)\log q=\bigl((1+\sqrt2)-\sqrt2\bigr)\log q=\log q
\]
per lane, although $Y$ is already present at $V$. A \emph{fixed} permutation would add nothing; the gain arises because $\pi$ is unknown above the axis. This value $1$ is the paper's illustrative instance. The bound actually proved \cite[Thm.~16.1]{OAI-ERH} tends to $(\sqrt2-1)/2\approx0.207$ per lane and per $\log q$, which suffices because only a fixed positive fraction of a fresh digit is needed.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}
  \fill[ink!8] (-2.8,0) rectangle (2.8,-1.5); \node[font=\footnotesize] at (1.9,-1.15) {$\pi$ known};
  \draw[ink!60,->] (-3.0,0)--(3.1,0);
  \fill (0,0) circle(1.8pt) node[below right]{$O$};
  \draw[tealblue,thick] (0,0)--(-1,1); \fill[tealblue] (-1,1) circle(2pt) node[left]{$V$: $Y$};
  \node[font=\footnotesize,align=center] at (0,-1.95) {one page: $Y$ at $O,V$; $\pi$ below the axis};
 \end{scope}
 \begin{scope}[xshift=7.2cm]
  \fill[tealblue!6] (-2.8,0) rectangle (2.8,1.5); \fill[rust!6] (-2.8,0) rectangle (2.8,-1.5);
  \draw[very thick,ink!70] (-2.8,0)--(2.8,0);
  \filldraw[fill=tealblue!15,draw=tealblue,thick] (0,0)--(-1,1)--(-1,-1)--cycle;
  \fill[tealblue] (-1,1) circle(2pt) node[left]{$V$};
  \fill[rust] (-1,-1) circle(2pt) node[left]{$V'$};
  \fill (0,0) circle(1.8pt) node[right]{$O$};
  \node[tealblue,font=\footnotesize] at (1.9,1.15) {page 1};
  \node[rust,font=\footnotesize] at (1.75,-1.15) {page 2, reflected};
  \node[font=\footnotesize,align=center] at (0,-1.95) {unfolded: $\pi Y$ at $V$ $\sim$ $Y$ at $V'$};
 \end{scope}
\end{tikzpicture}
\caption{Reflection by a controlled permutation (schematic). The page carrying $\pi Y$ unfolds into the reflected strip. The illustrative gain $W(\{O,V,V'\})-W(\{O,V\})=1$ (times $\log q$, per lane) exceeds the proved constant.}\label{fig:reflection}
\end{figure}

\emph{The angular clock (amplification under a width constraint).} Near $j=N$ the width cost of a product of $m$ factors would spoil the bound on the carries, so throughout $j\ge N/2$ the construction uses only $q$ factors \cite[\S2.7]{OAI-ERH}, and the missing multiplicity must come from elsewhere. Replacing a bit $b$ by $b^k$ costs no width, but then all $k$ factors point in the same direction and one of them may carry all the momentum: the problem of reflection, in a regime where reflection is too expensive. The idea is to turn changes of direction into multiplicity. An anchor direction defines a ``time'' $t(P)$ that depends only on the direction of $P$ and advances by exactly $s(Q)$ when a step $Q$ of the right kind is added (\cref{fig:clock}). Angular cuts before and after a multiplication then measure the horizontal momentum of the multiplier, and from the anchor to the output the clock must advance by an amount of order $1/q$ \cite[\S20]{OAI-ERH}. The exponential series is factored, in a fixed order since the restrictions destroy commutativity, into a fast part (slopes at least $v_0$) and a slow part \cite[Lemma~19.1]{OAI-ERH}. A \emph{bit identity} for idempotents \cite[Lemma~19.3]{OAI-ERH} then writes an idempotent $M$ as a combination of slow terms, each of which moves the clock by less than $2kv_0$, and of terms with at least $k$ fast factors. A block that must move the clock further can therefore come only from the latter, and each fast factor contributes a tag. In the paper $k\approx m(\log m)^3$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.7cm,y=1.7cm,font=\small,>=Stealth]
 \draw[->,ink!60] (-.1,0)--(2.6,0) node[right]{$s$};
 \draw[->,ink!60] (0,-.1)--(0,1.35) node[above]{$r$};
 \draw[dashed,ink!50] (0,1) node[left]{$1$}--(2.5,1);
 \foreach \x/\n in {1/0,1.5/1,2.25/2}{\draw[ink!50] (0,0)--(\x,1); \fill (\x,1) circle(1.5pt) node[above]{$P_\n$};}
 \draw[very thick,tealblue,->] (1,1)--node[below]{$Q_1$}(1.5,1);
 \draw[very thick,rust,->] (1.5,1)--node[below]{$Q_2$}(2.25,1);
 \node[font=\footnotesize,align=left,anchor=west] at (2.7,0.6) {time $t=s/r$ depends only on the direction:\\ $t(P_0)=1,\ t(P_1)=1.5,\ t(P_2)=2.25$;\\ each step advances $t$ by $s(Q_i)$};
\end{tikzpicture}
\caption{An ideal angular clock (after \cite[Fig.~19.1]{OAI-ERH}). If each multiplier $Q$ has $r(Q)=0$ and $r=1$ along the path, the time advances by the horizontal momentum $s(Q)$.}\label{fig:clock}
\end{figure}

Finally, an assembly estimate \cite[Prop.~14.3]{OAI-ERH} gives a lower bound in which the large sharing baselines in $H$ and $J$ cancel. The precision choices in the proof of Theorem~5.6 \cite[\S14.4]{OAI-ERH} make the remaining losses $o(A)$, including the carry cost $O((\log\log m)^{C_0})$ per output, so the final-copy gain survives.

\subsection{The contradiction, and where the exponent $\frac12$ comes from}\label{subsec:sqrt}
Both theorems hold for the \emph{same} $H$ and $J$. If RH failed, applying \cref{thm:upper} to the family of \cref{thm:lower} would give $c_0A-o(A)\le o(1)$, which is impossible as $A=\lfloor\sqrt{\log m}\rfloor\to\infty$.

Where does the critical line come from? Three quantities must be balanced:
\begin{enumerate}[label=(\alph*)]
\item \emph{What a zero gives.} By the explicit formula, a zero with real part $\beta_*$ makes the weighted prime sum near $X$ deviate from its main term by a relative amount about $X^{\beta_*-1}$. After the selection of $E$ in \cref{subsec:excess} this deviation is positive.
\item \emph{What multiplicity does with it.} Each output passes $m$ tags, so the surplus seen by the arithmetic side is about $mX^{\beta_*-1}$. It must grow: the proof needs at least $m^\xi$.
\item \emph{What multiplicity costs.} To pass $m$ tags at horizontal momentum $1$, each of the $m$ factors of an output must carry momentum about $1/m$ (\cref{ex:slope}), so the low signals that supply the tags have frequency bands starting near $1/m$. A low signal whose band starts at $s_i$ enters the archimedean side with weight proportional to $1/s_i$: the relevant measure on momenta, $d\Lambda=d\mu\,d\rho/\rho^2$ in polar coordinates $P=\rho(\cos\theta,\sin\theta)$, gives mass $s(P)/s_0$ to the momenta $tP$ with $t\,s(P)\ge s_0$ \cite[\S7.4, Lemma~12.1]{OAI-ERH}. So each factor costs about $m$, and the $m$ factors of an output cost about $m^2$. This is the angular budget, $\le n\,m^{2+50\xi}$ in total \cite[(5.3)]{OAI-ERH}. Where the prime excess is used, the tested momenta have scale about $1/X$, and the archimedean expense enters the increment multiplied by this scale \cite[\S12]{OAI-ERH}. So the proof needs $m^{2+O(\xi)}=o(X)$.
\end{enumerate}
With $\xi=\delta/1000$ and $10\delta<\beta_*-\frac12$, the choice $m\asymp X^{1/2-\delta}$ gives both $mX^{\beta_*-1}\gg m^\xi$ and $m^{2+60\xi}=o(X)$. These two inequalities explain the threshold $\frac12$ for this construction: it is where a gain linear in $m$ meets a cost quadratic in $m$, measured against a budget linear in $X$.

As a heuristic consistency check (ours), critical-line zeros suggest fluctuations near the square-root scale in prime sums (\cref{subsec:explicit}), so a construction of this kind using multiplicities well beyond $X^{1/2}$ would be suspicious; this does not show that every variant must pay a quadratic cost, since such zeros do not imply \eqref{eq:excess}. For curves the exponent $\frac12$ is optimal: the Hermitian curve over $\F_{Q}$, $Q=r^2$, has genus $g=r(r-1)/2$ and $r^3+1=Q+1+2g\sqrt Q$ rational points.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\caption{Bombieri's argument and the OpenAI proof (the first six rows after \cite[Table~2.1]{OAI-ERH}).}\label{tab:stepanov}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}p{.33\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}@{}}
\toprule
 & Curve over $\F_Q$ & RH over $\Q$ (OpenAI)\\
\midrule
counted & rational points $\ne P_\infty$ & primes, weight $d_p\log p$\\
local vanishing & $v(P)^Q=v(P)$ & $z^p\equiv z\pmod p$ (Dwork: $d_p$)\\
high power & $f=(\sum_iu_iv_i^r)^r$ & $b^m\equiv b\pmod q$ for digits\\
multiplicity & $\ge r=\sqrt Q$ at each zero & $m\asymp X^{1/2-\delta}$ tags for every splitting\\
global bound & pole order $\le ar+bQ$ & $\log|y|\le m\log q+o(\log m)$\\
must survive & $f\in\Phi(\ker\Psi)$, $f\ne0$ & $e(T)\ge c_0A-o(A)$\\
source of $\frac12$ & $r\cdot r\lesssim Q$ & $m\cdot m\ll X$ (angular budget)\\
nonvanishing & used inside the inequality: $f\neq0$ & the row above: a separate lower bound for the quantity bounded above\\
\bottomrule
\end{tabular}
\end{table}

The analogy in \cref{tab:stepanov} is structural, not formal. In Bombieri's argument $Q=r^2$ is imposed by the $r$-th-power identity, and the result has the optimal exponent with a non-optimal constant. In the OpenAI proof the constraint $m^2=o(X)$ is one-sided, a margin $\delta>0$ is indispensable, and no sharpness is claimed. The cost per unit of multiplicity is a degree for curves and, for primes, the inverse $1/s_i\approx m$ of the frequency of a tag source.
\section{From the rationals to arbitrary number fields}\label{sec:numberfields}

\subsection{What changes}
When $\Q$ is replaced by a number field $K$ of degree $d$, the geometric construction is essentially unchanged. The analytic and arithmetic inputs change in four places \cite[\S\S3, 4]{OAI-ERH}.

\emph{Galois reduction.} If ERH fails for $k$, it fails for the Galois closure $K$ of $k$ over $\Q$: every strip zero of $\zeta_k$ is a zero of $\zeta_K$ \cite[Prop.~3.4]{OAI-ERH} (\cref{sec:statements}). The Lean development instead uses Artin's formalism at the level of prime sums, writing the prime series of $k$ as a combination of Frobenius-weighted prime series of $K$ (\cref{sec:formalization}).

\emph{What is counted.} The proof still counts \emph{rational} primes $p$, unramified in $K$, now with a Frobenius weight. Fix $h\in G=\mathrm{Gal}(K/\Q)$. Then
\[
 S(X,s;E)=\sum_{sp/X\in E}d_p\log p\sum_{v\mid p,\ \mathrm{Frob}_v=h^{-1}}\frac{[K_v:\Q_p]}{d},
\]
with main term $(\log q)/d$. The inverse $h^{-1}$ appears because $\mathrm{Frob}_v=h^{-1}$ gives $h(z)^p\equiv z\pmod v$. The explicit formula is applied to the abelian factorization of $\zeta_K$ over cyclic subextensions $K/K^U$, whose $L$-functions are Hecke $L$-functions.

\emph{The digit prime.} The auxiliary prime $q$ is replaced by a principal prime $\mathfrak p=(\alpha)$ of degree one above $q$, unramified, so that $\OO_K/\mathfrak p^j\cong\Z/q^j$. The paper takes $q$ completely split; the Lean code needs only these properties. One also needs \emph{balanced} generators $\beta_j$ of $\mathfrak p^j$ with $|\sigma(\beta_j)|\asymp q^{j/d}$ at every embedding $\sigma$, which Dirichlet's unit theorem supplies. The ``digits'' are residues modulo $\alpha$, and $J$ lives over $\F_q$. Primes that split completely in the normal closure of the Hilbert class field of $K$ qualify, and Chebotarev's theorem gives infinitely many; the Lean code uses an idelic argument instead.

\emph{Sizes and tags.} Sizes are measured at every embedding, and the output size bound becomes $m(\log q)/d+o(\log m)$, matching the main term $m(\log q)/d$ of the prime sum at multiplicity $m$. The tag test is run at places $v\mid p$ with Frobenius $h^{-1}$, with signals conjugated by $h$.

What does \emph{not} change is the plane, the number $m$ of tags, the width calculus, the reflection argument, the slope filters and the clock. The main terms $m(\log q)/d$ cancel between the prime sum and the sizes, and the surplus $m^\xi$ carries no factor $d$ \cite[\S5.4]{OAI-ERH}. For $K=\Q$ we have $d=1$, $h=\mathrm{id}$ and $\alpha=\beta_1=q$, with $\beta_j=q^j$.

\subsection{Why the method is uniform in $K$}
We see three reasons; this is our interpretation. (1)~The analytic input is Hecke's theory of abelian $L$-functions (the abelian factorization of $\zeta_K$ over cyclic subextensions, with continuation and functional equation), together with Brauer induction and Chebotarev's theorem; no further automorphy and no complex multiplication are used. (2)~The arithmetic input is the \emph{universal} congruence $h(z)^p\equiv z$ modulo a place with Frobenius $h^{-1}$. (3)~The auxiliary object, a placed tensor with integral entries, makes sense over $\OO_K$ as well as over $\Z$, and the tensor product formula (\cref{thm:pf}) is stated for all number fields at once.

\subsection{The corollaries}
A finite-order Hecke character factors through a finite abelian extension, whose Dedekind zeta function is the product of the corresponding Hecke $L$-functions, all holomorphic in the strip; ERH for that extension therefore locates their zeros. For Artin $L$-functions, Brauer induction writes them as products of integer powers of Hecke $L$-functions, which locates their zeros and poles in the strip \cite[\S20.8]{OAI-ERH}. GRH for Dirichlet characters is the case of cyclotomic fields. In the Lean development these deductions use a formalization of class field theory (existence and reciprocity) from a shared library (\cref{sec:formalization}).
\section{The two proofs compared}\label{sec:comparison}

We now compare the OpenAI proof (OA) with the Alp\"oge--Claude proof as shortened by Sernau and collaborators (AC). Where it matters we also mention Alp\"oge's original development. In our reading the shortened development is a substantial reorganization of Alp\"oge's proof rather than a different proof: it goes through GRH first, replaces slope inequalities by Gram determinants and bounds for Tate--Shafarevich groups by twists \cite{Eto2026shortened}. The evidence for the AC column below is in \cite{Eto2026v1,Eto2026shortened,Eto2026monograph}. In \cref{tab:compare} each mechanism receives one of four verdicts: \emph{same} (mathematically the same mechanism), \emph{same principle} (the same principle realized by different objects), \emph{similar} (equivalence unconfirmed) and \emph{one proof only}.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3pt}
\caption{Mechanisms in the two proofs, and what replaces what.}\label{tab:compare}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.15\linewidth}@{}}
\toprule
mechanism & Alp\"oge--Claude (shortened) & OpenAI & verdict\\
\midrule
toy model & factorials ($a!$) & Vandermonde $=\prod_{j\le M}j!$ & same\\
auxiliary object & Gram determinant of $m$-fold theta lifts & 0/1 placed label tensor & same principle\\
divisibility & height-2 Lubin--Tate at inert $p$; $\gamma_p=\frac p{p^2-1}$ & Dwork's splitting function at every unramified $p$ of a class; $d_p=\frac{p-1}{p^2}$ & same principle\\
amplification ledger & gain $\times m$, fixed cost once & the same lesson & same principle\\
amplification mechanism & tower of $m$ theta lifts & Frobenius at a fixed $q$; tags via slope filters & one proof only (each)\\
matching the main term & exact period (Kronecker) & $N\mathfrak p^j=q^j$, balanced generators & similar\\
quadratic cost & lift cost $\propto m$ & tag sources at frequency $1/m$ & similar\\
denominators & Selmer/Sha (Galois cohomology) & no projection denominators: nothing is projected & AC only\\
product formula & classical (Liouville) & tensor product formula & same principle\\
nondegeneracy & $Z(\xi)\neq0$ with an exact formula & $e(T)\ge c_0A$, without counted primes & one proof only (each)\\
placement, soft-max law, tags, reflection, $J$ & --- & yes & OA only\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What survives}
In both proofs one global object is bounded once in size, its divisibility at each prime is exhibited after a prime-dependent integral change of coordinates (twists chosen per prime in AC, integral bases chosen per prime in OA), and the two are compared through a product formula. This is Chebyshev's principle in product-formula form, and the toy versions are literally the same: the Vandermonde determinant of $0,1,\dots,M$ is the superfactorial $\prod_{j\le M}j!$, and OA's per-prime count $\sum_j\lfloor j/p\rfloor$ is the first Legendre term of its $p$-adic valuation. Both proofs also state the same amplification lesson. Powering one object multiplies divisibility and size alike, so the multiplicity must enlarge the divisible part without enlarging the part of the size that does not cancel; compare ``the fixed cost and the signal grow together'' \cite[\S2]{Eto2026v1} with ``a trivial way to increase multiplicity is to raise the Vandermonde determinant $n$ to the $m$th power'', which ``multiplies both $\log|n|$ and the degree $d$'' \cite[\S1.2]{OAI-ERH}.

Both proofs, finally, balance a gain linear in $m$ against a cost quadratic in $m$, within a budget linear in the scale. Whether the two quadratic costs are avatars of one constraint is unclear. In AC the cost per lift comes from the level and the operator degrees, and in our earlier reading we could not identify the essential comparison \cite{Eto2026shortened}; in OA it comes from the frequency of the signals that supply tags. Both analogies with Bombieri's $r\cdot r\lesssim Q$ are analogies of type, not of argument. The logic also differs: AC proves a square-root bound for a prime sum and then excludes zeros by Landau's argument (\cref{subsec:explicit}), whereas OA fixes a hypothetical zero of real part $\beta_*>\frac12$ and needs only $m\approx X^{1/2-\delta}$.

\subsection{What is replaced}
\emph{Divisibility.} In AC the multiplicative (height-one) logarithm is useless, because its denominators consume all of $v_p(a!)$, where $a$ is the number of derivatives. This forces a height-two formal group, and with it complex multiplication and inert primes. OA's divisibility does not come from derivatives, and its amplification mechanism involves no differentiation. Factorials do occur in the exponential series, but Dwork's choice $\pi^{p-1}=-p$ absorbs them, leaving the positive rate $d_p$ at height one at \emph{every} unramified prime (\cref{subsec:tags}). The rates $\gamma_p=\frac1p+\frac1{p^3}+\dots$ and $d_p=\frac1p-\frac1{p^2}$ agree to first order. In our reading this change of divisibility source is a main reason why the OpenAI proof needs no CM structure.

\emph{Multiplicity.} AC obtains $m$ copies of the gain from $m$ lifts, each contributing the same derivatives. OA obtains it from Frobenius, in the spirit of Bombieri, but at two different primes: Frobenius at the counted primes $p$ gives vanishing, Frobenius at the auxiliary prime $q$ gives the high power, and $b^m$ is invisible modulo $q$. Making each of the $m$ factors supply one tag at every counted prime has no counterpart in AC; it is the purpose of the tag calculus and the tools of \cref{subsec:tools}.

\emph{Cost control.} In AC the denominators that arise when integral vectors are projected onto spaces of lifts are measured by Selmer or Tate--Shafarevich groups. OA never projects: its label tensors have entries $0$ and $1$, and the tensors fed to the product formula are integral by construction. Its costs are explicit instead, namely the reduction loss $H(T)-J(\overline T)$, the residue allowances $\Blow$, the carries between digits and the angular budget.

\subsection{The inversion}
Both proofs bound one quantity from two sides, but, in the central comparison, the deepest arithmetic sits on opposite sides (\cref{fig:inversion}). In AC the nondegeneracy side needs it: the theta lifts must not vanish, and an exact formula for their size, made affordable by Galois cohomology, is required. In OA the nondegeneracy side needs no counted primes and no excess; its depth is geometric and tensor-theoretic (mean widths, the CAT(0) page extension, base-$q$ digit arithmetic), and in the Lean development it is proved for \emph{every} pair of functionals satisfying the axioms of \cref{def:H}. All the analytic arithmetic and the arithmetic at the counted primes (the zero, the explicit formula, Dwork's estimate, the product formula) sits in the upper bound.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
 b/.style={rectangle,rounded corners=2pt,draw=ink!50,align=center,text width=5.6cm,minimum height=.95cm},
 a/.style={b,fill=rust!8,draw=rust},
 g/.style={b,fill=tealblue!8,draw=tealblue}]
 \node[font=\small\bfseries] at (0,2.1) {Alp\"oge--Claude (shortened)};
 \node[font=\small\bfseries] at (7,2.1) {OpenAI};
 \node[g] at (0,1.1) {\textbf{upper}: divisibility $\times m$ lifts (CM, Lubin--Tate), size estimates};
 \node[a] at (0,-0.2) {\textbf{lower (nondegeneracy)}: $Z(\xi)\ne0$, exact period (Kronecker, Rallis), Selmer/Sha denominators};
 \node[a] at (7,1.1) {\textbf{upper}: zero $\Rightarrow$ excess, Dwork tags, tensor product formula};
 \node[g] at (7,-0.2) {\textbf{lower (nondegeneracy)}: $e(T)\ge c_0A$ by mean width, reflection, clock; no counted primes};
 \node at (3.5,-1.15) {\tikz{\fill[rust!8,draw=rust] (0,0) rectangle (.3,.2);} where the deepest arithmetic sits \qquad \tikz{\fill[tealblue!8,draw=tealblue] (0,0) rectangle (.3,.2);} the other side};
\end{tikzpicture}
\caption{The inversion, in our reading. In both proofs one quantity is bounded from two sides. The deepest arithmetic sits on opposite sides.}\label{fig:inversion}
\end{figure}

\subsection{Trade-offs}
The verdicts of \cref{tab:compare} record which mechanisms correspond. They do not say what each proof achieves that the other does not, and the more general final theorem of OA does not make the intermediate results of AC redundant. \Cref{tab:tradeoffs} records, for each aspect, what is distinctive to each proof and what it costs. We compare with the November proof of AC only; the later announcement of ERH by Alp\"oge \cite{AlpogeAnn} cannot be assessed, since its proofs have not appeared.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\caption{Distinctive gains and costs of the two proofs, in our reading. Entries on what a proof does not give refer to the present argument only; they are not claims that the method cannot give it.}\label{tab:tradeoffs}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.15\linewidth}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.27\linewidth}@{}}
\toprule
aspect & distinctive gains of AC & distinctive gains of OA & what it costs\\
\midrule
quantitative output & an unconditional one-sided square-root bound for a weighted prime sum, proved by the mechanism itself before zeros are excluded (classically it also follows from GRH) & zeros excluded directly from one hypothetical zero; only $m\approx X^{1/2-\delta}$ needed & OA: no corresponding direct prime-sum bound established by the present argument (such bounds follow classically from ERH)\\
scope & RH and Dirichlet GRH established by an independent automorphic and arithmetic-geometric route & ERH for all number fields; finite-order Hecke; Artin zeros and poles & AC: mechanism tied to $\Q$ (CM field, cyclotomic host)\\
divisibility & a direct link between prime sums and height-two formal groups of CM curves, with the Legendre-type rate $\gamma_p$ & divisibility at every unramified prime with an explicit rate $d_p$, independent of any auxiliary field & AC: CM and height-two formal groups\\
amplification & amplification inside automorphic forms: the tower is an object of the theta correspondence & multiplicity from the single congruence $b^m\equiv b$, uniform in $K$ & OA: tag combinatorics, slope filters, angular clock\\
cost control & denominators measured by Selmer and Tate--Shafarevich groups, tying the argument to arithmetic geometry & explicit geometric budgets; nothing is projected & AC: cohomological control; OA: digit construction, carries, angular budget\\
nondegeneracy & nonvanishing with an exact period formula (Kronecker, Rallis) & a lower bound independent of the counted primes, valid for every pair $(H,J)$ satisfying the axioms & AC: exact period formula and its cohomological control; OA: spectral geometry, reflection, pressure over $\F_q$\\
connections & theta correspondence, CM theory, Galois cohomology & tensor spectra, convex geometry, heights; a new theory (ATG) & OA: ATG and the tensor product formula must be built\\
\bottomrule
\end{tabular}
\end{table}

The table shows a displacement of difficulty rather than a simplification. Complex multiplication, theta towers and the cohomological control of projection denominators leave the central mechanism of OA. In their place come the construction of arithmetic tensor geometry and its product formula, the combinatorics of tags, the spectral geometry behind reflection, the digit construction with its angular budget, and the analysis of pressure leading to the activation inequality. Conversely, AC proves its square-root bound for a prime sum directly, as an intermediate theorem, before any zero is excluded. The bound itself also follows classically from GRH, but AC obtains it without passing through the location of zeros, and the present argument of OA does not supply such a route. Whether the method of OA, run in the direction of AC, can give such bounds for prime sums in Frobenius classes directly is open (\cref{sec:conclusion}).

\subsection{What lies beyond the paradigm}
Four ingredients of OA have, as far as we can see, no counterpart in AC, and they are not instances of the three mechanisms. The first is \emph{nondegeneracy as a quantity}. Bombieri needs $f\neq0$, and AC needs nonvanishing together with an exact formula. OA needs a separate lower bound for the very quantity that the inequality bounds from above, $e(T)\ge c_0A-o(A)$. Why this bound grows with $A$ is explained in \cref{sec:unified}. The second is the use of \emph{positions}: placing tensor legs in the plane, with the mean width as the temperature of the soft maximum, creates a measurable difference between ``available together'' and ``available separately'', which keeps the extra digits independent while the summands of $y$ are certified. The third is the \emph{tag calculus}: momenta, splittings and slope filters extend ``the valuation of a convolution'' from polynomials to placed tensors. The fourth is \emph{reflection}: the second page of the plane, supplied by the CAT(0) structure of spectral spaces, lets two copies of one factor be separated by a permutation without losing information.

\subsection{Why every number field?}
OA reaches all number fields, while AC as it stands treats Dirichlet $L$-functions. The ties of AC to $\Q$ lie in its \emph{mechanism}, not in its target: the imaginary quadratic auxiliary field and the CM curve, Kronecker's limit formula, the cyclotomic host field (which yields a congruence condition on the primes and hence statements about Dirichlet characters), zero-density estimates for quadratic twists, and Euler systems of Gauss sums. This says nothing about whether that method could be extended. In OA the dependence on $K$ is concentrated in substantial but standard arithmetic inputs: Hecke's analytic continuation and functional equation, the explicit formula for abelian $L$-functions, Chebotarev's theorem, class field theory (for principal primes and the corollaries) and balanced generators. The geometric construction is essentially independent of $K$ (\cref{sec:numberfields}).

Is arithmetic tensor geometry the reason for the generality? Only partly, in our view. The decisive simplification is the choice of a universal source of divisibility and the absence of automorphic objects. What arithmetic tensor geometry contributes is a non-automorphic auxiliary object strong enough to carry the argument. The paper's own first attempt with a single determinant fails \cite[\S1.2]{OAI-ERH}; what replaces it is a functional that measures information in a placed tensor and obeys a product formula over every number field.
\section{A common scheme, and where it stops}\label{sec:unified}

Can the Mertens argument, Bombieri's argument, the Alp\"oge--Claude proof and the OpenAI proof be seen as instances of one statement? The following proposition is elementary; its use is to make precise what is common and what is not. Fix a finite set $S$ of ``counted places'' with weights $w_v>0$, a main term $M$, a multiplicity $m\ge1$ and a constant $c\ge0$. Consider auxiliary objects $T$, each with a \emph{load} $\kappa(T)\ge0$ measuring how much of $T$ is subject to the multiplicity, local savings $\sigma_v(T)\ge0$ for $v\in S$, a size $h(T)$ and an \emph{entropy term} $\mathcal E(T)\ge0$, subject to
\begin{align*}
 &\text{(PF)} &&\textstyle\sum_{v\in S}\sigma_v(T)\le h(T)+\mathcal E(T),\\
 &\text{(Div)} &&\sigma_v(T)\ge m\,\kappa(T)\,w_v\quad(v\in S),\\
 &\text{(Ht)} &&h(T)\le\kappa(T)\,(mM+c).
\end{align*}

\begin{proposition}\label{prop:scheme}
Let $\varepsilon=\sum_{v\in S}w_v-M$. Then $\kappa(T)\,(m\varepsilon-c)\le\mathcal E(T)$ for every such $T$.
\end{proposition}
\begin{proof}
By (Div), (PF) and (Ht), $m\kappa\sum_Sw_v\le\sum_S\sigma_v\le h+\mathcal E\le\kappa(mM+c)+\mathcal E$. Subtract $m\kappa M$.
\end{proof}

The proposition can be used in two ways, which differ in how the nondegeneracy of the auxiliary object enters the final contradiction. In the first, which we call the \emph{qualitative regime}, nondegeneracy is used inside the inequality: $\kappa\in\{0,1\}$ and $\mathcal E$ does not depend on $m$. If some $T$ is nondegenerate ($\kappa(T)=1$), then $\varepsilon\le(c+\mathcal E)/m$; multiplicity divides the fixed cost, and the bound is reached within one application of (PF). In the second, the \emph{entropic regime}, nondegeneracy is used through a second bound: $\mathcal E(T)\le\kappa\log(e\ell/\kappa)$ for some $\ell\ge\kappa>0$. Put $\varrho=m\varepsilon-c$. Then $\log(e\ell/\kappa)\ge\varrho$, that is, $\kappa(T)/\ell\le e^{1-\varrho}$. The load is forced to be exponentially small, but it need not vanish, and a contradiction requires a \emph{second, independent} lower bound for a quantity whose upper bound is derived from the smallness of the load. The names refer only to this distinction. Both kinds of argument need precise estimates: Bombieri needs exact pole orders, and the Alp\"oge--Claude proof needs precise size and error estimates, including an exact period formula. The question is \emph{where} nondegeneracy is used, not whether the proof is quantitative.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3pt}
\caption{Instances of \cref{prop:scheme}. The Mertens and Bombieri columns are exact; in the Mertens column all quantities are normalized by the degree $d=\binom{M+1}2$, with $w_p=\frac1d\sum_{j\le M}\lfloor j/p\rfloor\log p$. The last two are schematic: no canonical $\kappa,h,c$ are specified for the Alp\"oge--Claude proof, and the OpenAI column is the paper's single-power model computation, not its activation inequality.}\label{tab:scheme}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.09\linewidth}>{\raggedright\arraybackslash}p{.18\linewidth}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.21\linewidth}>{\raggedright\arraybackslash}p{.23\linewidth}@{}}
\toprule
 & Mertens (\cref{subsec:vandermonde}) & Bombieri (\cref{subsec:bombieri}) & Alp\"oge--Claude (schematic) & OpenAI (model)\\
\midrule
object & $n=\prod_{i<j}(y_j-y_i)$ & $f=(\sum u_iv_i^r)^r$ & Gram determinant of $m$-fold lifts & one entry $\binom{\ell}{k}z^k$ of a translation matrix\\
(Div) & Fermat, per degree & $v(P)^Q=v(P)$; $f$ an $r$-th power & Lubin--Tate jets, repeated by $m$ lifts & Dwork; $m$ tags per output\\
(PF) & $\frac1d\sum_pv_p(n)\log p\le\frac1d\log|n|$ & zeros $\le$ poles & Liouville & tensor product formula\\
(Ht) & $\frac1d\log|n|\le\log Y$ & pole order $ar+bQ$ & size estimates, exact period & $\log|z|\le m\log q+o(\log m)$\\
$m$; $M$; $c$ & $1$; $\log Y$; $0$ & $r$; $Q=r^2$; $(2g+1)Q-r$ & lifts; main term; tower cost $\sim m^2$ & tags; $\log q$; $o(\log m)$\\
$\mathcal E$; load & $0$; $n\neq0$ & $0$; $f\neq0$ & errors without $m$; $Z(\xi)\neq0$ & $\log\binom{\ell}{k}$; degree $k$ of $z$\\
regime & qualitative & qualitative & qualitative & entropic\\
\bottomrule
\end{tabular}
\end{table}

For the Bombieri column take $S$ the rational points other than $P_\infty$, $w=1$, $m=r$, $\kappa=1$, $\sigma_P=\mathrm{ord}_Pf$, $h$ the pole order and $M=Q$. Then $c=(2g+1)Q-r$, and the proposition gives $(N-1)-Q\le(2g+1)r-1$, which is Bombieri's bound. For the OpenAI column (\cref{subsec:upper}) the load $\kappa=k$ is the exponent of an output $z$ in one entry of a translation matrix, $\sigma=kmS(X,s;E)$ is the score reduction certified by the tags, $h\le k(m\log q+o(\log m))$, $\mathcal E=\log\binom{\ell}{k}\le k\log(e\ell/k)$ and $\varrho=m^\xi/2$. The conclusion $k/\ell\le e^{1-\varrho}$ is the model computation of \cite[\S2.6]{OAI-ERH}. In the proof, the activation inequality \cite[Thm.~11.2]{OAI-ERH} plays this role for the limiting exponent per copy in nearly optimal sectors, and turning ``the load is small'' into $e(T)\le o(1)$ is the long technical part of the paper, not covered by the proposition.

\emph{What the scheme explains.} The product formula plays the same role in all four arguments: it adds local savings at many places against one size. Amplification is the factor $m$ in (Div). Naively replacing a fixed integer by its $m$-th power multiplies both divisibility and size; Bombieri's $r$-th power is effective because a separate kernel construction controls its poles, and the tensor proof obtains its multiplicity through tags and a geometric construction. The scheme also locates the quadratic cost without explaining it. In Bombieri's argument the cost sits in $c\asymp m^2$ together with $M=m^2$, so that $\varepsilon\le c/m\asymp m$ is a bound of size $\sqrt Q$ relative to the main term $Q$. In AC, schematically and in our reading, the tower cost would sit in $c$. In OA it is not in (Ht) at all, but a constraint on the admissible range of $m$ (\cref{subsec:sqrt}).

\emph{What it does not explain.} The proposition is trivial. A deeper unification would have to explain uniformly where (Div) and (Ht) come from, and in particular why multiplicity costs about $m$ per unit. The four sources of multiplicity (Fermat, Frobenius on a curve, a tower of theta lifts, Frobenius at a second prime with slope filters) are genuinely different, and we see no evidence for such a unification.

\emph{What it isolates.} In our reading the scheme isolates the main structural novelty of the OpenAI proof, which works in the entropic regime. The inequality bounds the load (in the proof, the exponent per copy $\bar k$, hence the gain in pressure), and after the conversion of \cite[\S12]{OAI-ERH} this becomes the upper bound $e(T)\le o(1)$. Nondegeneracy enters as a lower bound for that same quantity $e(T)$, proved by a separate construction; the load and $e(T)$ are different quantities. Logically, against $e(T)\le o(1)$ any fixed positive lower bound would suffice. The lower bound grows with $A$ for other reasons: the construction itself loses $O((\log\log m)^{C_0})$ per output to carries \cite[\S14]{OAI-ERH}, so the gain must outgrow these losses, and the Lean development weakens the upper bound to ``bounded by a constant'', against which an unbounded lower bound is necessary (\cref{sec:formalization}). This separation is, in our reading, why the lower bound can avoid the counted primes and the excess, and why its auxiliary functional is usefully continuous and additive, a soft logarithmic rank. A nonzero \emph{integral} determinant has absolute value at least $1$; this qualitative test of nonvanishing does not by itself supply the continuously varying load that the OpenAI argument uses.
\section{Formalization, verification scope and limitations}\label{sec:formalization}

Three different questions can be asked about a formal proof: (i) does the Lean kernel accept the proof, and from which axioms; (ii) do the proved theorems have exactly the types of the challenge statements; and (iii) do the challenge statements say what mathematicians mean by RH, GRH, ERH and the Hecke and Artin statements? Machine checks answer the first two; the third is a question of mathematical meaning. We have addressed all three ourselves, on one machine (\cref{fig:verification}), at the pinned commit \texttt{0a7d702} \cite{OAI-LEAN}. The logs, reproduction scripts and Lean audit files are available from the author on request.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,
 st/.style={rectangle,rounded corners=2pt,draw=ink!50,fill=ink!4,align=center,minimum height=1.35cm,text width=2.6cm},
 ck/.style={rectangle,rounded corners=2pt,draw=tealblue,fill=tealblue!8,align=center,minimum height=1.35cm,text width=2.6cm},
 hm/.style={rectangle,rounded corners=2pt,draw=rust,fill=rust!8,align=center,minimum height=1.35cm,text width=2.6cm},
 ar/.style={-{Stealth[length=4pt]},ink!60}]
 \node[st] (src) at (0,0) {Lean source\\(1083 files, unchanged)};
 \node[ck] (ker) at (3.25,0) {kernel\\build, \texttt{leanchecker},\\lean4lean};
 \node[ck] (cmp) at (6.5,0) {Comparator\\same types,\\three axioms};
 \node[hm] (sem) at (9.8,0) {statement audit\\definitions $\leftrightarrow$\\textbooks};
 \draw[ar] (src) -- (ker); \draw[ar] (ker) -- (cmp); \draw[ar] (cmp) -- (sem);
 \node[align=center,text width=5.6cm,anchor=north] at (4.9,-0.85) {\textcolor{tealblue}{machine-checked on this machine}};
 \node[align=center,text width=3.0cm,anchor=north] at (9.8,-0.85) {\textcolor{rust}{human judgement,\\supported by Lean lemmas}};
\end{tikzpicture}
\caption{Three questions about a formal proof, and how we checked each. The last step cannot be fully mechanized: it compares formal definitions with textbook ones.}\label{fig:verification}
\end{figure}

\subsection{The formal statements and their meaning}\label{subsec:formaldetails}
\emph{ERH and analytic continuation.} Mathlib's \lean{NumberField.dedekindZeta} is only the Dirichlet series $\sum_{\mathfrak a}N\mathfrak a^{-s}$; outside $\Re s>1$ it takes the junk value $0$. The challenge statement therefore says: for every function $Z$ that is holomorphic on $\C\setminus\{1\}$ and agrees with the series on $\Re s>1$, every zero of $Z$ in the open strip has real part $\frac12$. Read in isolation, this would be vacuous if no such $Z$ existed. The solution proves the stronger internal statement
\[
 \begin{aligned}
 &\forall K\ \exists g\colon\C\to\C\ \text{entire},\quad g(1)\neq0,\quad g(s)=(s-1)\zeta_K(s)\ (\Re s>1),\\
 &\qquad g(s)=0,\ 0<\Re s<1\ \Rightarrow\ \Re s=\tfrac12 ,
 \end{aligned}
\]
and derives the challenge statement by the identity theorem on the connected set $\C\setminus\{1\}$. The continuation is constructed from Hecke's theory in a shared library, not assumed.

To test this reading we wrote our own Lean file, \texttt{StandardERH.lean}. It states the textbook ERH independently of the challenge file: for every number field there is a function $f$, analytic on $\C\setminus\{1\}$, equal to $\sum_{n\ge1}a_K(n)n^{-s}$ on $\Re s>1$ (with $a_K(n)$ the number of ideals of norm $n$, written out by hand), with a simple pole at $1$, unique on $\C\setminus\{1\}$ with these properties, and with all its zeros in the strip on the critical line. (Since $f$ is a function on all of $\C$, its value at the pole is not determined by these conditions and plays no role.) We proved in Lean that the hand-written series equals Mathlib's \lean{dedekindZeta} at every $s$; that the textbook statement follows from OpenAI's internal theorem; that it implies the challenge statement and, given the continuation theorem (which carries no critical-line content), conversely, both implications being stated for fields in the lowest universe \lean{Type}; and that the challenge statement is not vacuous, since an admissible $Z$ exists for every number field, in every universe, and is unique on $\C\setminus\{1\}$. All of these theorems compile and depend only on the three standard axioms.

\emph{Hecke and Artin.} Both statements have the form ``there are Euler factors $D_v$ of the prescribed shape such that, for every finite set $S$ of primes, there is a meromorphic $L$ equal to $\prod_{v\notin S}D_v(s)^{-1}$ on $\Re s>1$, with the stated regularity in the open strip''. An existential statement of this kind could be satisfied trivially by a degenerate choice. Our audit rules this out in Lean. The Euler factors are uniquely determined at every prime, and for a Hecke character the factor does not depend on the choice of uniformizer; $L$ is uniquely determined by $D$ and $S$; for the trivial character $L$ equals $\zeta_K$ on $\Re s>1$; and ``regular'' means meromorphic order $0$, so no zero and no pole, independently of value conventions. Removing finitely many Euler factors changes $L$ by factors whose zeros lie on $\Re s=0$, so the statements are uniform in $S$. The Hecke statement covers every idele class character of finite order. The Artin statement covers every finite-dimensional complex representation of every finite Galois group $\mathrm{Gal}(F/K)$, with Artin's Euler factors (the arithmetic Frobenius acting on inertia invariants); it asserts that the zeros \emph{and poles} in the open strip lie on the critical line, and does not assert Artin's holomorphy conjecture. Archimedean $\Gamma$-factors are omitted, which is harmless inside the strip.

\emph{Verdict.} \Cref{tab:statementaudit} summarizes our classification. The Hecke and Artin statements quantify over fields and representation spaces in the lowest universe only; this loses nothing mathematically, but no formal transport is given. That Mathlib's adeles, ideal norms, inertia groups and Frobenius elements are the textbook objects is a matter of reading definitions. We read them and found them standard, but this step is human judgement.

\begin{table}[ht]
\centering\small
\caption{Statement audit of the five Comparator theorems. ``Match'' means that, after tracing all definitions, the formal statement is the standard one.}\label{tab:statementaudit}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}>{\raggedright\arraybackslash}p{.50\linewidth}>{\raggedright\arraybackslash}p{.15\linewidth}@{}}
\toprule
statement & what was checked & verdict\\
\midrule
RH & Mathlib's \lean{RiemannHypothesis}; equivalent to the strip form (Lean) & match\\
GRH, primitive $\chi$ & excluded points are genuine trivial zeros $\le0$ (Lean); implies the strip form & match\\
ERH, all $K$ & equivalent (for $K$ in \lean{Type}) to an independently stated textbook ERH; non-vacuous in every universe; $Z$ unique on $\C\setminus\{1\}$ (Lean) & match\\
Hecke, finite order & $D$ and $L$ unique; trivial character gives $\zeta_K$ (Lean); finite order imposed & match ($K$ in \lean{Type})\\
Artin, zeros and poles & $D$ unique; Artin's Euler factors; no holomorphy claimed & match ($K,F,V$ in \lean{Type})\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent compilation, axioms and kernel checks}\label{subsec:ourchecks}
All checks in this subsection were run by us on one machine (an Apple M5 with 24\,GB of memory, under macOS), with the toolchain pinned by the repository (Lean v4.34.1) and Mathlib at the pinned revision. \Cref{tab:ourchecks} lists them.

\begin{table}[ht]
\centering\small
\caption{Our checks of the development at commit \texttt{0a7d702}.}\label{tab:ourchecks}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.15\linewidth}>{\raggedright\arraybackslash}p{.54\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}@{}}
\toprule
check & what was done & result\\
\midrule
build & the $1\,083$ files of the import closure, copied unchanged (verified by hashes), compiled from source; Mathlib from the official binary cache & success, 11 min; only the five intended \texttt{sorry} placeholders (in the two challenge files)\\
axioms & \texttt{\#print axioms} for the five theorems and eleven key internal theorems (internal ERH, continuation, product formula, both bounds, final contradiction, prime target, digit primes, Hecke and Artin reductions, class field theory); scan of the compiled environment & only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}\\
kernel replay & \texttt{leanchecker -{}-fresh}: every declaration of the solution's environment, Mathlib and core included, replayed into a fresh kernel & no error, 16 min\\
independent kernel & lean4lean, a separate implementation of Lean's type checker written in Lean, on the same environment ($820\,536$ declarations) & no error, 17 min\\
Comparator & both challenge files & both accepted\\
\bottomrule
\end{tabular}
\end{table}

The environment scan found no axiom declared outside the Lean core, and none of the core's other axioms (\texttt{sorryAx}, \texttt{Lean.ofReduceBool}, \texttt{Lean.trustCompiler}, \dots) is reached by the five theorems. These results are our own. Two published reports describe similar checks by others \cite{Rubinstein-ERHcheck,Sutherland-ERH}: Rubinstein's report states that its checks were executed by an AI agent (Claude Code), and the other is an unsigned report hosted on Sutherland's page. Our runs agree with both.

Our runs have limits. On macOS, Comparator's sandbox (\texttt{landrun}, Linux only) is unavailable, and we used the unsandboxed shim shipped with Comparator; the sandbox is meant to stop a malicious solution from interfering with the checker while it is built, so without it Comparator's guarantee is formally weaker. The solution modules had also been compiled before Comparator was run, contrary to one of its stated assumptions; the kernel replays do not depend on that assumption. To read the project's files we built lean4lean, Comparator and its exporter with the project's toolchain version (v4.34.1) instead of their own pinned one. The \texttt{leanchecker} replay uses the same kernel implementation as Lean itself and guards against tampering with the environment, not against kernel bugs; the lean4lean replay guards against bugs in Lean's C++ kernel, while sharing the toolchain and the already produced compiled environment. We did not run the nanoda kernel, which requires a Rust toolchain.

\subsection{Size and shape}
The two solution modules and their transitive imports within the repository comprise $1\,081$ files (the $1\,083$ compiled modules minus the two challenge files) and $199\,784$ lines; the unsigned report hosted on Sutherland's page gives the same counts \cite{Sutherland-ERH}. The directory of the ERH proof proper has $631$ files and about $78\,000$ lines ($39\%$). A shared transcendence library (family 382 of the repository) has $377$ files and about $105\,000$ lines ($53\%$); it supplies the adelic and tensor infrastructure, the tensor-height results from which the product formula is proved, Hecke's continuation, Chebotarev's theorem and class field theory. The rest is a probability library (about $13\,000$ lines) and the flat mean-width law from the Euclidean tensor library (family 379, about $3\,300$ lines).

Being imported is not the same as being used. On the compiled environment we computed every declaration reachable from the types and proof terms of the five theorems, which is what the kernel actually checks: about $136\,000$ declarations, of which about $105\,000$ are in Mathlib and $22\,600$ in the repository. Of the $1\,081$ imported files, $70$ contribute no declaration at all. Five of these are tactic code, used only during elaboration; the others include the entire probability library, whose $36$ files enter through a single import and none of whose $1\,041$ declarations is used. In the ERH directory, $626$ of the $631$ files contribute. The line counts thus measure what must be compiled, and the import-closure size should not be interpreted as the minimal size of the proof.

\subsection{The logical skeleton}
The formal proof of ERH is a short argument by contradiction (thirteen tactic lines \cite[\texttt{Comparison/CriticalLine.lean}]{OAI-LEAN}) from four propositions.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}p{.50\linewidth}>{\raggedright\arraybackslash}p{.18\linewidth}@{}}
\toprule
Lean proposition & content & paper\\
\midrule
\lean{PrimeTarget} & a zero off the line yields a Galois $K$ and a frequent prime excess & Lemma 3.3\\
\lean{HasDigitPrimes} & principal unramified degree-one primes $(\alpha)\mid q$ with balanced powers, $q$ arbitrarily large & Def.~3.2, (3.10)\\
\lean{ArithmeticBound} & there are $H,J$ such that, under the excess, the excess per output of every admissible family is eventually bounded by a constant & Thm 5.5\\
\lean{GainLowerBound} & for \emph{all} $H,J$ satisfying the axioms, admissible families with arbitrarily large excess per output exist ($q\ge10^6$) & Thm 5.6\\
\bottomrule
\end{tabular}
\end{center}
Compared with the paper, both quantitative ends are weakened symmetrically: ``$e(T)\le o(1)$'' becomes ``bounded by a constant'' (the witness in the source is $5$), and ``$e(T)\ge c_0A-o(A)$'' becomes ``unbounded''. This is all the contradiction needs. Both propositions use the same Lean predicate \lean{Admissible}, a variant of \cite[Def.~5.3]{OAI-ERH} with explicit parameters (for example, the output height allowance is $C\sqrt{\log m}$ instead of $o(\log m)$).

Two features of this skeleton are instructive. First, the constructive half is proved for \emph{every} pair of functionals satisfying the axioms of \cref{def:H} (formalized as \lean{ColdPrice}); the existence of the special functional with a product formula is needed only on the arithmetic side. Second, the formal proof of the product formula, in a finite and integral form, does not import \cite[Thm.~A.1]{OAI-ADL} as a statement. It is a specialization of that theorem, proved by a partly different route: the minimal modular plane and the square amplification follow \cite{OAI-ADL} closely, for $d=2$, while the finite places, the envelope and the selection step are handled differently, and thermalization, descent and an ultralimit then give a single functional over $\overline\Q$. For the use made of it in the ERH proof the formal version is as strong as \cite[Thm.~4.2]{OAI-ERH}. This comparison rests on our reading of the source, not on a machine check.

\subsection{Paper and code}
We classified the main results of \cite{OAI-ERH} by their Lean counterparts (\cref{app:lean}). The logical architecture is the same, but several steps take different routes: the Galois reduction uses Artin's formalism at the level of prime sums, the explicit formula is used in a one-sided form with a contour shift over a fixed rectangle, the random rounding is replaced by a deterministic selection, the digits are assembled by a per-index ledger, and the bit identity is replaced by a Pascal recurrence. Some statements are formalized in greater generality than needed: the mean-width law on convex patches holds in any finite dimension, and the tag test quantifies over all fields. We found no formalization of the converse direction of \cite[Thm.~3.1]{OAI-ERH} or of the corollary on primes in short intervals; neither is needed for the Comparator statements.

\emph{How much arithmetic tensor geometry is formalized.} No theorem of \cite{OAI-EUC,OAI-ATG,OAI-ADL} is itself a Comparator statement, and the challenge files import only Mathlib; tensor results are checked by the kernel only as lemmas on the way to the five theorems. Within that scope the reachable part is a planar, finite-place slice of the theory: the axioms of a planar geometric functional; the planar spectral laws used by the reflection estimate (mean width, joint convexity, copying and the three-point label); the existence of a minimal homogeneous modular \emph{two}-dimensional flat over each relevant number field; the height estimate for integral tensors; and a finite-place envelope that yields the product formula tensor by tensor. Some general results are formalized but not used, such as the CAT(0) completion of modular spectral spaces, homogenization by dilation and a density lemma. Others appear only in the papers: spectral flats in every dimension and in Hilbert space \cite[Thms.~1.1--1.2]{OAI-EUC}, the quantitative bounds of \cite{OAI-ATG}, the archimedean local functionals and the Hodge-theoretic parts of \cite{OAI-ADL}. ERH, in its Lean form, does not need them.

\subsection{Trust-relevant constructs and remaining limitations}
A scan of the $1\,081$ files, after removing comments and strings, finds no \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{implemented\_by}, \texttt{extern} or \texttt{unsafe}. It finds one \texttt{opaque} constant with a provided value, whose type carries its own specification, and eleven \texttt{maxHeartbeats} settings. The compiled environment also contains $43$ compiler-generated opaque constants for non-terminating definitions in tactic code, none of them reachable from the five theorems.

Our machine checks establish the derivability of the five formal statements from the three standard axioms. Our statement audit supports their correspondence with the intended mathematical statements; matching formal definitions with textbook ones remains human judgement, supported but not replaced by our audit lemmas. Neither establishes that the Lean proof follows the paper: the correspondence of \cref{app:lean} and the comparison with \cite{OAI-ADL} above rest on reading the source. The trusted base includes the Lean kernel, the Mathlib binary cache, the compiler toolchain and the operating system.
\section{Concluding remarks}\label{sec:conclusion}

The most important lesson of this analysis, in our reading, concerns nondegeneracy. In Bombieri's argument, and in the Alp\"oge--Claude proof, the statement that the auxiliary object is not zero is one ingredient of a single inequality. In the OpenAI proof it has become a quantity, the excess per output, which arithmetic bounds from above and geometry bounds from below; the lower bound uses neither the counted primes nor the excess of primes. What makes this possible is an auxiliary object that is neither automorphic nor a single number: a tensor with placed legs, measured in characteristic $0$, at the primes $p$ and modulo $q$ by functionals that do not increase under local maps (integral ones at the finite places), are additive, and are tied to archimedean size by a product formula. In this sense arithmetic tensor geometry plays for tensors the role that heights play for numbers, and the price of the new route is paid in that theory and in the geometric construction rather than in complex multiplication, theta lifts and the Galois-cohomological control of denominators.

Several questions remain open for us. Is the quadratic cost in the two proofs one constraint or two? Can the method, run in the direction of the Alp\"oge--Claude proof, give explicit square-root bounds for prime sums in Frobenius classes directly, by the mechanism itself? Is the residue-field functional new in \cite{OAI-ERH}, or does it appear in earlier papers of the series? On the formal side, the proof of the product formula in the Lean development is a specialization of \cite[Thm.~A.1]{OAI-ADL} with a partly different proof (\cref{sec:formalization}). Is its dual, ticket-based comparison equivalent to the blocked comparison of \cite{OAI-ADL}? Relatedly, how does it avoid the trace step of \cite[\S A.6]{OAI-ADL}, and do its diagonal and robust constructions correspond to the general theory of \cite{OAI-ATG}? Finally, the correspondence between the Lean proof and the paper, step by step, still rests on reading; the formal statements themselves we have checked as described in \cref{sec:formalization}.
\section{Use of AI tools}\label{sec:ai}
The reading of the papers and of the Lean development, the numerical checks, the verification runs of \cref{sec:formalization} and the drafting of this paper were carried out with AI tools: Anthropic's Claude (Opus 5.5) in Claude Code, with review by ChatGPT and Codex (OpenAI). The human author directed the work and chose its scope and presentation. Any remaining errors are the author's responsibility, and corrections are welcome.

\appendix
\section{Glossary of notation}\label{app:glossary}

\begin{center}\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.20\linewidth}>{\raggedright\arraybackslash}p{.62\linewidth}>{\raggedright\arraybackslash}p{.12\linewidth}@{}}
\toprule
symbol / term & meaning & where\\
\midrule
\endhead
placed tensor, leg & a tensor with a point of $\R^2$ attached to each index (leg); legs at one point are grouped & \S\ref{subsec:H}\\
tensor restriction & applying one linear map at each point & \S\ref{subsec:positions}\\
$W(S)$ & mean width of $S\subset\R^2$: half the perimeter of the convex hull ($W(\{x,y\})=|x-y|$) & \S\ref{subsec:H}\\
$h_S(P)$ & support function $\max_{x\in S}x\cdot P$ & \S\ref{subsec:H}\\
wire; $D_S(N)$ & $\sum_se_s\otimes e_s$ on two points; a label of size $N$ shared by all points of $S$ & \S\ref{subsec:H}\\
$H$ & geometric tensor functional (characteristic $0$): a soft log-rank with temperature $W$ & Def.~\ref{def:H}\\
$\soft_W$ & $W\log\sum_je^{c_j/W}$ (maximum if $W=0$) & Def.~\ref{def:H}\\
cost & increase of the functional caused by an operation (e.g.\ a copy) & \S\ref{subsec:H}\\
held, holding & a value is held at a point (polytope) if it is determined by the labels there (at each vertex) & \S\ref{subsec:pressure}\\
$\mathcal P$, $\lambda$ & tensor functional at a finite place; exchange rate between information and size & \S\ref{sec:atg}\\
$B_v(T)$ & supremum of the admissible $\mathcal P(T)$ at $v$ & Thm.~\ref{thm:pf}\\
$\|T\|_v$, $\|T\|_{v,2}$ & largest entry at a finite place; Euclidean norm at an infinite place & \S\ref{sec:atg}\\
$J$ & residue-field functional over $\F_q$, $J(\overline T)\le\mathcal P(T)\le H(T)$ & Prop.~\ref{prop:J}\\
read, baseline & a value made available through shares on polytopes; its value for $x=0$ & \S\ref{subsec:pressure}\\
pressure & normalized limit of a functional plus a score per unit of degree, over sectors of tensor powers & \S\ref{subsec:pressure}\\
sector & block of a tensor power on which the total degree is fixed & \S\ref{subsec:pressure}\\
$X$, $p$ & scale of the counted primes; a counted prime & \S\ref{subsec:parameters}\\
$q$, $\mathfrak p=(\alpha)$ & fixed auxiliary prime; a principal degree-one prime above it & \S\ref{subsec:parameters}, \S\ref{sec:numberfields}\\
$m$ & multiplicity (a power of $q$), $m\asymp X^{1/2-\delta}$ & \S\ref{subsec:parameters}\\
$A$ & number of extra base-$q$ digits, $\lfloor\sqrt{\log m}\rfloor$ & \S\ref{subsec:parameters}\\
$\delta,\ \xi$ & margin fixed by the zero; $\xi=\delta/1000$ & \S\ref{subsec:parameters}\\
$d_p$ & $(p-1)/p^2$, Dwork's slope & \S\ref{subsec:tags}\\
$E$, $S(X,s;E)$ & window of logarithmic length $\log q$; weighted prime sum & \S\ref{subsec:excess}\\
$\mathcal I$ & set of dilations on which the excess holds & \S\ref{subsec:excess}\\
momentum $P=(s,r)$ & point of the dual plane; $s(P)$ its horizontal coordinate & \S\ref{subsec:objects}\\
signal, low signal & a function of the row label; one whose residue is copied to supply tags & \S\ref{subsec:objects}\\
output, lane & a value whose exact copy is measured & \S\ref{subsec:objects}\\
$T\subset T^+$ & centered label tensor; with residue and exact copies added & \S\ref{subsec:objects}\\
$\Blow$ & allowance for the residue copies & \S\ref{subsec:eT}\\
$e(T)$ & excess per output & \eqref{eq:eT}\\
tag & a certificate of one unit of multiplicity at a momentum & \S\ref{subsec:tags}\\
frequency band & set of scales, a finite union of intervals, at which a low signal can supply tags & \S\ref{subsec:objects}\\
activation inequality & the tensor product formula applied once to a nearly optimal sector; bounds the exponent per copy $\bar k$ & \S\ref{subsec:upper}\\
admissible & satisfying the size, budget and tag requirements & \S\ref{subsec:eT}\\
$\Omega$ (aperture), $\Delta$ & $\{s>0,\ 2\le r/s\le3\}$; $\int_\Omega s\,d\mu\approx0.0271$ & \S\ref{subsec:gainidea}\\
$c_0$ & $\Delta\log q/100$ & \S\ref{subsec:parameters}\\
$N$ & number of digit positions in the construction, $m^{1+2\xi}$ & \S\ref{subsec:tools}\\
$\beta_j$ & balanced generator of $\mathfrak p^j$ ($=q^j$ for $K=\Q$) & \S\ref{sec:numberfields}\\
\bottomrule
\end{longtable}
\end{center}
\section{Paper and Lean: a correspondence table}\label{app:lean}

The table lists the results of \cite{OAI-ERH} (with its printed numbers) discussed in this paper together with Lean declarations located by reading the source text at commit \texttt{0a7d702}. After compiling the development we confirmed that every file or directory listed contains declarations used in the proof terms of the five final theorems. The classification itself rests on reading. The classes are: (A) the same statement and proof; (B) a different formulation or a specialization; (C) probably equivalent, to be confirmed; (D) a different proof route; (E) not found. All paths are relative to \texttt{OAI/NumberTheory/ExtendedRiemannHypothesis/}.

\begin{center}\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}>{\raggedright\arraybackslash}p{.10\linewidth}@{}}
\toprule
Paper & Lean & Class\\
\midrule
\endhead
Thm.~1.1 (ERH) & \leanb{Main.dedekindZeta\_criticalLine}; challenge form in \leanb{FormalConjectures.lean} & B\\
Hecke continuation (cited) & \leanb{Zeta/Continuation.lean} (shared $L$-function theory) & ---\\
Cor.~1.2 (Hecke, Artin) & \leanb{LFunction/CriticalStrip.lean}, \leanb{LFunction/Orders.lean} & B\\
Final contradiction & \leanb{Comparison/CriticalLine.lean}: \leanb{critical\_line\_of\_comparison} & B\\
Prop.~3.4 (Galois reduction) & \leanb{Primes/Theorem.lean} via \leanb{frobZeta} & D\\
Explicit formula (3.8) & \leanb{Primes/Gaussian/*} (one-sided, fixed rectangle) & D\\
Randomized rounding & \leanb{Primes/Round/*} & D\\
Lemma~3.3 & \leanb{Primes/Target.lean}: \leanb{PrimeTarget} & B\\
Converse of Thm.~3.1 & --- & E\\
Def.~3.2, (3.10) (digit prime) & \leanb{Primes/Digit/Defs.lean}: \leanb{DigitPrime} & B\\
Axioms of $H,\mathcal P$ (\S4.2) & \leanb{Price/Defs.lean}: \leanb{Price}, \leanb{ColdPrice} & A/B\\
Thm.~4.2 (product formula) & \leanb{Price/ProductFormula.lean}, \leanb{Price/Global.lean}: \leanb{ColdPrice.exists\_pf} & B (statement), D (proof)\\
Lemma~4.3 ($J$) & \leanb{Price/Residue.lean}: \leanb{ColdPrice.ProductFormulaAt.exists\_reduction} & B\\
{}[\citen{OAI-EUC}]: Thm.~5.3, Prop.~3.3, Cor.~3.4, Thm.~4.3, Lemmas~2.1--2.3 & \leanb{TensorRate/*}, \leanb{SpectralPrice/Existence.lean} (general laws) & B\\
Dwork step, weight $d_p$ & \leanb{Pressure/Tag/Dwork.lean}: \leanb{dwork\_integral} & B\\
Thm.~9.2 & \leanb{Pressure/Exchange/TagPressure.lean} & B/C\\
Thm.~10.1 (transfer) & \leanb{Activation/Transfer/*} & B\\
Thm.~11.2, Cor.~11.3 & \leanb{Activation/Gain/*} & B\\
Thm.~5.5 & \leanb{Activation/Statement.lean}, \leanb{Activation/Theorem.lean} & B\\
Tag test, $e(T)$, $\Blow$ & \leanb{Comparison/\{TagTest,Gain,LowSignal\}.lean} & B\\
Aperture mass $\Delta$ & \leanb{Comparison/Aperture.lean} & C\\
Thm.~13.2 (digits) & \leanb{Comparison/DigitCircuit.lean} & B\\
Prop.~14.3 (assembly) & \leanb{DigitSum/*} & D\\
Thm.~16.1 (reflection) & \leanb{Reflection/Mirror/*} & B\\
Lemma~16.3 & \leanb{Reflection/Mirror/FitTheorem.lean} & D\\
Thm.~17.1 (filtered power) & \leanb{Resonance/*} & B\\
Thm.~20.1 (clock) & \leanb{Clock/*} & B/D\\
Thm.~5.6 & \leanb{Comparison/Gain.lean}: \leanb{GainLowerBound}; \leanb{Comparison/UnboundedGain.lean} & B\\
Cor.~A.1 (short intervals) & --- & E\\
\bottomrule
\end{longtable}
\end{center}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\providecommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}